\documentclass[aps,prl,reprint,groupedaddress,amsmath,amssymb,floatfix]{revtex4-2}
\usepackage[T1]{fontenc}
\usepackage{amsthm}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[colorlinks=true,allcolors=blue!55!black]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\braket}[2]{\langle #1\vert #2\rangle}
\newcommand{\tr}{\operatorname{Tr}}
\def\SupplementLink{\hyperlink{supplement.0}{Supplemental Material}}
\newcommand{\step}[1]{\emph{#1}---}
\hypersetup{pdftitle={Finitely Many Nonlocal Boxes Simulate Every Two-Qubit State but Not Maximally Entangled Qutrits},pdfauthor={Islam Faisal}}

  \newtheorem{proposition}{Proposition}
  \newtheorem{corollary}{Corollary}

\begin{document}

\title{Finitely Many Nonlocal Boxes Simulate Every Two-Qubit State but Not Maximally Entangled Qutrits}

\author{Islam Faisal}
\affiliation{Boston University\\ \textup{\href{mailto:islam@bu.edu}{islam@bu.edu}}}

\date{January 1, 2027}

\begin{abstract}
How many nonlocal boxes do two separated observers need to reproduce the correlations of a quantum state? We consider exact simulation of local projective measurements with unlimited shared randomness (one uniform draw from $[0,1]$) and nonsignaling boxes with finite alphabets. Carlos de Gois, Thyago S.~R. Santos, and Carlos Vieira recently showed that simulating maximally entangled ququarts requires unbounded classical communication. This rules out simulation by any finite collection of such nonsignaling boxes. However, they showed that $357$ bits suffice for any two-qutrit state.

It remained to determine the smallest local dimension in which simulation by such boxes fails. We show that it is three. No finite collection of such boxes can simulate a maximally entangled pair of qutrits, even if the parties use the boxes adaptively. On the other hand, five Popescu--Rohrlich (PR) boxes suffice for every two-qubit state if used adaptively, with later inputs based on earlier outputs. Seven suffice nonadaptively, with all inputs chosen in advance. Two PR boxes in parallel suffice when Alice chooses any binary measurement and Bob chooses from an informationally complete set of three binary measurements, such as the Pauli measurements $X$, $Y$, and $Z$. We leave open Nicolas Gisin's more general question of whether two PR boxes suffice for every two-qubit state when both parties can choose arbitrary projective measurements.
\end{abstract}

\makeatletter
\g@addto@macro\frontmatter@abstract@produce{%
  \par\smallskip
  \noindent\makebox[\textwidth][c]{%
    \begin{minipage}{0.87\textwidth}\raggedright\footnotesize
      \textit{Use of AI.} This manuscript is almost ``raw AI material''. It grew out of an interactive dialogue with AI out of interest in quantum nonlocality and PR boxes. OpenAI's Codex obtained the results and proofs. Anthropic's Claude prepared the first draft with high-level guidance, which Codex subsequently reviewed and revised. Both tools contributed to the literature search and computational verification. A memory agent (\href{https://ibsema.ai}{ibsema.ai}) was used to organize everything. The contributor will post a human-revised version to arXiv.
      \par\smallskip
      \noindent\textit{Interactive simulator.} OpenAI's Codex created a static web page illustrating the two-qubit PR box protocols and the qutrit impossibility proof. It is available at \url{https://decltypeme.github.io/nonlocal-boxes/}.
    \end{minipage}}%
  \par\smallskip}
\makeatother
\maketitle

Consider a Bell experiment~\cite{bell} in the form of the Clauser--Horne--Shimony--Holt (CHSH) game~\cite{chsh,chtw}. Alice and Bob receive independent, uniformly random bits $x$ and $y$, respectively, and return bits $a$ and $b$ without communicating~\cite{chtw}. They win if
\begin{equation}
 a\oplus b=xy . \label{eq:pr}
\end{equation}
Since the answers must differ only when $x=y=1$, always answering $0$ wins with probability $3/4$, the best possible with shared randomness alone~\cite{chtw}. Measuring a singlet raises the winning probability to $\cos^2(\pi/8)\simeq0.854$, the quantum limit~\cite{chtw,tsirelson}.

Why can't they win every time? Popescu and Rohrlich asked whether the quantum bound follows from the prohibition of faster-than-light signaling~\cite{pr}. For each $x,y$, a Popescu--Rohrlich (PR) box chooses uniformly between the two winning pairs and gives Alice $a$ and Bob $b$~\cite{pr,blmppr}. They always win, yet the box is \emph{nonsignaling} because each output is a fair bit regardless of the other party's input~\cite{pr,blmppr}.

What would be possible if such boxes existed~\cite{popescu}? Van Dam showed that with enough PR boxes and one bit from Alice, Bob could compute any Boolean function of their two input strings~\cite{vandam}.

A PR box beats a singlet in the CHSH game~\cite{tsirelson,pr}. Can one box and shared randomness reproduce the singlet correlations for \emph{every} pair of spin directions without communication? Cerf, Gisin, Massar, and Popescu showed that they can~\cite{cgmp}.

This suggests using the PR box as a unit of nonlocality~\cite{bp}. To simulate a Bell experiment, Alice and Bob can supplement shared randomness with communication~\cite{maudlin,bct,steiner} or with nonsignaling boxes~\cite{blmppr,bp}. For the singlet, Toner and Bacon showed that one bit from Alice to Bob suffices~\cite{tonerbacon}. Table~\ref{tab:threshold} compares the two costs for general states.

\begin{table}[!b]
\caption{\label{tab:threshold}Exact simulation of local projective measurements with shared randomness. Upper bounds hold for all states, lower bounds for the maximally entangled state. The communication bounds for $d\ge3$ and the last entry follow from the work of de Gois, Santos, and Vieira~\cite{dsv}. Our results are in bold.}
\begin{ruledtabular}
\begin{tabular}{ccc}
$d$ & Classical communication & Nonsignaling boxes\\
\hline
$2$ & 1 trit~\cite{rq} & \textbf{5 PR boxes}\\
$3$ & 357 bits~\cite{dsv} & \textbf{Unbounded}\\
$\ge4$ & Unbounded~\cite{dsv} & Unbounded~\cite{dsv,sm}
\end{tabular}
\end{ruledtabular}
\end{table}

Brunner, Gisin, and Scarani showed that one PR box cannot simulate some partially entangled states of two qubits~\cite{bgs}. Gisin asked whether two suffice for every two-qubit state~\cite{gisin}. Tang, Wang, and Bai recently proved that finitely many suffice for each state~\cite{twb}. For $\cos\theta\ket{00}+\sin\theta\ket{11}$, with $0<\theta<\pi/4$, their bound of $128\cot^4\theta$ diverges as $\theta\to0$, although the product state at $\theta=0$ needs no boxes~\cite{twb}. They asked whether a single bound holds for all pure two-qubit states~\cite{twb}.

How does the cost of simulation depend on the local dimension? For one-way communication, de Gois, Santos, and Vieira found a threshold at dimension four~\cite{dsv}. They showed that $357$ bits suffice for every two-qutrit state and all local measurements with finitely many outcomes (Corollary~C.1 of Ref.~\cite{dsv}). In dimension four and above, no fixed number of bits suffices for a maximally entangled pair, even for binary projective measurements (Theorem~C.5 and Corollary~C.6 of Ref.~\cite{dsv}).

Their impossibility result carries over to nonsignaling boxes~\cite{dsv,sm}. To simulate a PR box, Alice and Bob share a fair bit $a$ and Alice sends $x$ to Bob, who outputs $a\oplus xy$~\cite{cgmp}. More generally, one message of bounded length suffices to simulate any finite collection of nonsignaling boxes with finite alphabets (Sec.~VII of the Supplemental Material~\cite{sm}).

\begin{center}
\emph{At what local dimension does exact simulation with finitely many nonsignaling boxes first fail? Is it four, as de Gois, Santos, and Vieira~\cite{dsv} found for one-way communication, or already three?}
\end{center}

We show that the answer is three. No finite collection of such boxes suffices for all local projective measurements on a maximally entangled pair of qutrits (Theorem~\ref{thm:qutrits}).

Why do the two thresholds differ? For a maximally entangled pair of qutrits, Alice's outcome selects one of three rows of a matrix of conditional probabilities [Eq.~\eqref{eq:born}]. With a message from Alice, Bob can sample his outcome from that row~\cite{dsv}. We show that a simulation with boxes would have to sample all three rows together and give a different outcome in each row [Eq.~\eqref{eq:perm} and Sec.~III of Ref.~\cite{sm}].

For qubits, we answer the question of Tang, Wang, and Bai~\cite{twb}. Five PR boxes suffice for every state, or seven in parallel (Theorem~\ref{thm:qubits}).

We also obtain a partial answer to Gisin's question~\cite{gisin}. If Bob chooses among three binary measurements known to both parties, two PR boxes in parallel suffice for every two-qubit state, even if Alice can make any binary measurement (Sec.~IX~A of Ref.~\cite{sm}). For example, Bob can choose among the Pauli measurements $X$, $Y$, and $Z$, which are informationally complete because their expectation values determine the state of a qubit~\cite{james}.

\step{Simulation with nonsignaling boxes.}A \emph{nonsignaling box} is a conditional probability distribution $P(a,b|x,y)$ in which the distribution of Alice's output $a$ does not depend on Bob's input $y$, and the distribution of $b$ does not depend on $x$~\cite{blmppr}. Each party can therefore enter its input and obtain its output without waiting for the other party~\cite{bg}. We consider boxes with finite sets of inputs and outputs, such as the PR box of Eq.~\eqref{eq:pr}~\cite{blmppr}.

Alice and Bob know the state $\rho$. Alice is given a measurement $\{E_a\}$ and Bob is given a measurement $\{F_b\}$. They cannot communicate. They share a random variable $\lambda$, which is independent of the measurements, and $n$ independent boxes, each of which they can query once. We include any private coins in $\lambda$ and allow the parties to query the boxes in different orders~\cite{bg}. A party chooses the input for a box as a function of its own measurement, of $\lambda$, and of the outputs that it has already obtained from other boxes~\cite{bp,fw,bg}. At the end each party announces an outcome. The protocol \emph{simulates} $\rho$ if the outcomes have the joint distribution $\tr[\rho\,(E_a\otimes F_b)]$ for all pairs of measurements. No run is discarded. We call a protocol \emph{parallel} if each party chooses all of its inputs before it looks at any output~\cite{twb}.

\pdfbookmark[1]{Qubits (Theorem 1)}{qubits}
\step{Qubits.}Our first result is the following.

\begin{theorem}\label{thm:qubits}
For every state $\rho$ of two qubits there is a protocol with shared randomness and five PR boxes that simulates all pairs of local projective measurements. There is also a parallel protocol with seven PR boxes.
\end{theorem}

These are upper bounds on every run, independent of the state. The first protocol uses at most three rounds. The same protocols simulate all local measurements with two outcomes (Supplemental Material~\cite{sm}, Sec.~I). We do not know whether five is the smallest number. By Ref.~\cite{bgs}, one box is not enough for some states. If Bob chooses among $m$ binary measurements known to both parties, then $m-1$ PR boxes in parallel suffice. One box suffices when both parties measure Pauli observables (Sec.~IX of Ref.~\cite{sm}).

\emph{Proof sketch.} For a mixed state, the parties first use $\lambda$ to sample a pure state from a decomposition of $\rho$. Product states need no boxes. In Schmidt bases, the remaining pure states have the form $\ket{\psi_\theta}=\cos\theta\ket{00}+\sin\theta\ket{11}$ with $0<\theta\le\pi/4$. Alice measures the spin along a direction with polar angle $\vartheta_A$ and azimuth $\varphi_A$, and Bob along a direction with angles $\vartheta_B$ and $\varphi_B$. The outcomes are $\pm1$. A party can exchange the two labels, so we assume that $\vartheta_A,\vartheta_B\le\pi/2$. The probability of $-1$ is then $w(\vartheta_A)$ for Alice and $w(\vartheta_B)$ for Bob, where
\begin{equation}
 w(\vartheta)=\frac{1-\cos2\theta\,\cos\vartheta}{2}\le\frac12 .
\end{equation}
Let $u=\min(\vartheta_A,\vartheta_B)$, $v=\max(\vartheta_A,\vartheta_B)$ and $\varphi=\varphi_A+\varphi_B$, and define the angle $\chi\in[0,\pi)$ by $\tan(\chi/2)=\tan(u/2)/\tan\theta$. Our starting point is an identity for the probability that both outcomes are $-1$:
\begin{equation}
 P(-1,-1)=w(u)\,\frac{1+\cos\chi\cos v+\sin\chi\sin v\cos\varphi}{2} . \label{eq:identity}
\end{equation}
Indeed, the party with the smaller polar angle obtains $-1$ with probability $w(u)$. The other qubit is then left in a pure state, whose Bloch vector makes the angle $\chi$ with the negative $z$ axis, and the fraction is the probability that the other party also obtains $-1$ (Supplemental Material~\cite{sm}, Sec.~II). The protocol has four steps.

\emph{Step 1: the marginals.} The parties share a number $U$ that is uniform in $[0,1/2]$. A party with $U>w(\vartheta)$ announces $+1$. A party with $U\le w(\vartheta)$ announces $\pm1$ with equal probabilities, as described in Step~2. Both parties compute the bits in Step~2 even if they will ignore them. Both use the random signs with probability $2w(u)$.

\emph{Step 2: the correlation.} Suppose that Alice holds a bit $g_A$ and Bob holds a bit $g_B$, that $G=g_A\oplus g_B$ is independent of $U$, and that
\begin{equation}
 \mathbb E\,(-1)^{G}=\cos\chi\cos v+\sin\chi\sin v\cos\varphi . \label{eq:target}
\end{equation}
Whenever Step~1 calls for a random sign, the parties use a shared fair bit $\kappa$ independent of all earlier choices. Alice announces $(-1)^{g_A\oplus\kappa}$ and Bob announces $(-1)^{g_B\oplus\kappa}$. Each sign is unbiased. When both use this rule, the conditional probability of two minus signs is $\Pr[G=0]/2$. By Eq.~\eqref{eq:identity}, the two marginals and $P(-1,-1)$ then have their quantum values, and these three numbers determine the distribution.

It remains to produce $G$. If Alice always had the smaller angle, one PR box would suffice, by the protocol for the singlet~\cite{cgmp}. The difficulty is that neither party knows which angle is smaller, and comparing the angles directly would require both settings. Instead, each party compares its own angle with shared random thresholds.

\emph{Step 3: a sampling rule.} By Refs.~\cite{cgmp,dlr}, one PR box gives Alice and Bob bits $c_A$ and $c_B$ such that $C=c_A\oplus c_B$ satisfies $\mathbb E\,(-1)^C=\cos\varphi$. They share a uniform bit that sets $(\xi,\eta)$ to $(\chi,v)$ or to $(v,\chi)$, and two numbers $R$ and $V$ that are uniform in $[0,1]$. If $\sin^2\xi\ge R$, let $G=C$, and replace $G$ by a fresh uniform bit when $\sin\eta<V\sqrt R$. Otherwise, let $G=0$ if $\cos\chi\ge0$ and $G=1$ if $\cos\chi<0$, and replace $G$ by a fresh uniform bit when $|\cos\eta|<V\sqrt{1-R}$. The first case occurs without replacement with probability
\begin{equation}
 \int_0^{\sin^2\xi}\min\Bigl(1,\frac{\sin\eta}{\sqrt r}\Bigr)dr=\sin^2\xi-\bigl[\max(\sin\xi-\sin\eta,0)\bigr]^2 ,
\end{equation}
and the average of this expression over the two orders is $\sin\chi\sin v$. In the same way, the second case occurs without replacement with probability $|\cos\chi|\cos v$. This gives Eq.~\eqref{eq:target}.

\emph{Step 4: evaluation with PR boxes.} In Step~3 the measurements enter only through $C$ and through comparisons of $\chi$ or $v$ with thresholds that are fixed by the shared randomness. The angle $\chi$ increases with $u$, so every comparison asks whether $u\ge\tau$ or whether $v<\tau$. Write $[\,\cdot\,]$ for the bit that is $1$ when the statement inside holds. Then
\begin{equation}
\begin{aligned}
 \relax [u\ge\tau]&=[\vartheta_A\ge\tau]\,[\vartheta_B\ge\tau],\\
 [v<\tau]&=[\vartheta_A<\tau]\,[\vartheta_B<\tau] .
\end{aligned} \label{eq:products}
\end{equation}
Each comparison is thus a product of a bit that Alice can compute and a bit that Bob can compute. Hence $G$ is a polynomial, modulo 2, in such bits and in $c_A$ and $c_B$. By Eq.~\eqref{eq:pr}, one PR box turns a product $xy$ into a sum $a\oplus b$ of one bit on each side~\cite{vandam}. So the parties obtain $g_A$ and $g_B$ with one box for each product of a bit of Alice and a bit of Bob, and terms with a common factor need only one box. At most four thresholds occur. We count the products in Sec.~II of the Supplemental Material~\cite{sm}. Seven boxes suffice when all inputs are chosen in advance. When the box for $C$ is queried first, four more boxes suffice. In two cases the parties use one of these four boxes first, then the other three in parallel. Two of the last three use a reply from the preceding round. \hfill$\square$

\pdfbookmark[1]{Qutrits (Theorem 2)}{qutrits}
\step{Qutrits.}We now consider two qutrits in the state $\ket{\Phi_3}=(\ket{00}+\ket{11}+\ket{22})/\sqrt3$. Bob measures in an orthonormal basis $F=(f_0,f_1,f_2)$ of $\mathbb C^3$. It is convenient to write Alice's basis as the complex conjugate of an orthonormal basis $E=(e_0,e_1,e_2)$. Then the outcomes $i,j\in\{0,1,2\}$ have the distribution
\begin{equation}
 P(i,j|E,F)=\tfrac13\,|\braket{e_i}{f_j}|^2 . \label{eq:born}
\end{equation}

\begin{theorem}\label{thm:qutrits}
No protocol with shared randomness and finitely many nonsignaling boxes with finite alphabets satisfies Eq.~\eqref{eq:born} for all pairs of orthonormal bases $E$ and $F$.
\end{theorem}

The boxes are arbitrary. Only their number and their alphabets are finite, and they may be chosen for this state. Two earlier results are close. Dupuis \emph{et al.}\ showed that every finite set of boxes fails to simulate some nonsignaling box~\cite{dupuis}, which need not be quantum. Zhang showed that no finite number of PR boxes wins a certain Bell game that two qutrits win with certainty, and that every finite set of boxes fails to simulate some quantum state, whose dimension depends on the set~\cite{zhang}. In Theorem~\ref{thm:qutrits} the state is fixed and the boxes are arbitrary.

\emph{Proof.} We assume that the parties' choices are jointly measurable in the bases and $\lambda$. Section~V of the Supplemental Material~\cite{sm} removes this assumption. The proof has three steps.

\emph{Step 1: from boxes to permutations.} Fix $\lambda$. Then each party follows a deterministic strategy. The strategy says which box to query next and with which input, given the outputs obtained so far, and which outcome to announce at the end. There are finitely many strategies. Let $\sigma=\sigma(E,\lambda)$ be Alice's strategy and $\omega=\omega(F,\lambda)$ be Bob's. A pair $(\sigma,\omega)$ determines a distribution $P_{\sigma\omega}(i,j)$ of the outcomes, and Alice's marginal depends only on $\sigma$, because the boxes are nonsignaling.

For each fixed pair of bases, both marginals are uniform for almost every $\lambda$. For $F=E$ the outcomes coincide with certainty, so Alice's marginal equals Bob's. For two nearby bases the outcomes coincide with high probability. A chain of $N$ small rotations takes $e_i$ to $e_j$ with a total discrepancy of order $1/N$, so outcome $i$ and outcome $j$ are equally likely. This is the argument of Barrett, Kent, and Pironio with the chained Bell inequality~\cite{bkp}.

Whenever the marginals are uniform, $3P_{\sigma\omega}$ is doubly stochastic. By the Birkhoff-von Neumann theorem~\cite{hornjohnson} it is a mixture of permutation matrices. We extend $\lambda$ to draw a permutation from this mixture for each such pair of strategies and use the identity for the other pairs. The result is a finite table of permutations $\pi_{\sigma\omega}$ of $\{0,1,2\}$ such that, for all $i$, $j$, $E$ and $F$,
\begin{equation}
 \Pr_\lambda\bigl[\pi_{\sigma(E,\lambda)\,\omega(F,\lambda)}(i)=j\bigr]=|\braket{e_i}{f_j}|^2 . \label{eq:perm}
\end{equation}
Equation~\eqref{eq:perm} is where boxes differ from communication. With communication, Alice can send a message that depends on her outcome $i$, and Bob samples $j$ from row $i$ of the matrix $|\braket{e_i}{f_j}|^2$. Reference~\cite{dsv} shows that a finite message suffices for this. With boxes, the parties must sample all three rows at once, and the three samples must be distinct.

\emph{Step 2: two forbidden transitions.} Consider a permutation $\pi$ with $\pi(0)\ne0$. Then $\pi(0)=j$ and $\pi(i)=0$ for some $i,j\ne0$ (Fig.~\ref{fig:perm}). By Eq.~\eqref{eq:perm}, the transition $i\mapsto0$ has probability zero when $e_i\perp f_0$, and the transition $0\mapsto j$ has probability zero when $e_0\perp f_j$. For each condition, draw the two orthogonal rays uniformly and complete the two bases independently and uniformly. Averaging Eq.~\eqref{eq:perm} in each experiment gives a sum of nonnegative terms equal to zero. Thus for almost every $\lambda$ and each pair $(\sigma,\omega)$ with $\pi_{\sigma\omega}=\pi$, the event that Alice follows $\sigma$ and Bob follows $\omega$ has probability zero in both experiments. This event is a product of a condition on $E$ and a condition on $F$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=0.8cm,font=\small,>={Stealth[length=2mm]}]
 \foreach \k in {0,1,2} {
   \node[circle,draw,inner sep=1.6pt,minimum size=5mm] (a\k) at (0,-\k) {$\k$};
   \node[circle,draw,inner sep=1.6pt,minimum size=5mm] (b\k) at (3.1,-\k) {$\k$};
 }
 \node[above] at (0,0.45) {Alice};
 \node[above] at (3.1,0.45) {Bob};
 \draw[->,thick,red!70!black] (a0) -- (b1);
 \draw[->,thick,blue!70!black] (a2) -- (b0);
 \draw[->,gray] (a1) -- (b2);
 \node[right,red!70!black,align=left] at (3.5,-1) {$0\mapsto j$: never\\ when $e_0\perp f_j$};
 \node[left,blue!70!black,align=right] at (-0.4,-2) {$i\mapsto 0$: never\\ when $e_i\perp f_0$};
\end{tikzpicture}
\caption{\label{fig:perm}A permutation that moves the outcome $0$ contains a transition out of $0$ and a transition into $0$ (here $j=1$ and $i=2$). Each of the two transitions is forbidden for certain pairs of bases. A pair of strategies that selects this permutation must respect both conditions.}
\end{figure}

\emph{Step 3: such events are rare when $e_0$ is close to $f_0$.} We say that a pair of orthonormal bases $(E,F)$ is a \emph{random completion} of a pair of rays if the two rays are placed in the prescribed columns and the remaining vectors of $E$ and of $F$ are chosen uniformly at random, independently for $E$ and $F$.

\begin{lemma}\label{lem:rare}
Let $\mathcal A$ and $\mathcal B$ be measurable sets of orthonormal bases of $\mathbb C^3$, and let $i,j\in\{1,2\}$. Suppose that $\Pr[E\in\mathcal A,\,F\in\mathcal B]=0$ when $(E,F)$ is a random completion of a uniformly random pair of orthogonal rays $e_i\perp f_0$, and also when it is a random completion of a uniformly random pair $e_0\perp f_j$. Let $(E,F)$ be a random completion of a uniformly random pair of rays $e_0$ and $f_0$ at angle $\delta$, that is, with $|\braket{e_0}{f_0}|=\cos\delta$. Then $\Pr[E\in\mathcal A,\,F\in\mathcal B]\le4\delta^2$ for all $\delta$, and this probability is $o(\delta^2)$ as $\delta\to0$.
\end{lemma}

By Step~2 and Eq.~\eqref{eq:perm}, for almost every $\lambda$ the lemma applies to each pair $(\sigma,\omega)$ with $\pi_{\sigma\omega}(0)\ne0$, with $\mathcal A=\{E:\sigma(E,\lambda)=\sigma\}$ and $\mathcal B=\{F:\omega(F,\lambda)=\omega\}$. There are finitely many pairs. We sum over them and average over $\lambda$, using the bound $4\delta^2$ and dominated convergence. So $\Pr[\pi(0)\ne0]=o(\delta^2)$ for the random bases of the lemma. But Eq.~\eqref{eq:perm} gives $\Pr[\pi(0)\ne0]=1-|\braket{e_0}{f_0}|^2=\sin^2\delta$. This is a contradiction. \hfill$\square$

The proof of Lemma~\ref{lem:rare} is in Sec.~IV of the Supplemental Material~\cite{sm}. Its idea is the following. For a function $h$ of rays, let $(Th)(x)$ be the average of $h$ over the rays that are orthogonal to $x$. In $\mathbb C^3$ these rays form a sphere. On harmonic polynomials of bidegree $(k,k)$, $T$ acts as $(-1)^k/(k+1)$. So $Th$ has one derivative in the mean-square sense. Since $h\ge0$ in our application, this derivative vanishes almost everywhere on the zero set of $Th$. The first condition of the lemma makes a function of this kind vanish on Bob's side, and the second condition does the same on Alice's side. Each side gives a factor $o(\delta)$, and the Cauchy-Schwarz inequality gives $o(\delta^2)$.

This also explains Table~\ref{tab:threshold}. In $\mathbb C^2$ only one ray is orthogonal to $x$, so $T$ does not smooth, in agreement with Theorem~\ref{thm:qubits}. In $\mathbb C^4$ one average over orthogonal rays gives two derivatives, and this is how Ref.~\cite{dsv} excludes finite communication. In $\mathbb C^3$ one average gives only one derivative, which is not enough to exclude communication. For boxes, the second forbidden transition supplies the missing factor.

\step{Dimension four and above.}A protocol with finitely many finite boxes can be simulated with finite one-way communication. Alice samples her outputs from the marginals of the boxes and sends all her inputs and outputs to Bob. Bob samples each of his outputs from the conditional distribution of the box. So Theorem~C.5 and Corollary~C.6 of Ref.~\cite{dsv} imply the last entry of Table~\ref{tab:threshold}: for $d\ge4$, finitely many boxes cannot simulate the maximally entangled state, even for measurements with two outcomes. The same argument applies to every pure state of Schmidt rank at least four (Supplemental Material~\cite{sm}, Sec.~VII).

\step{Which measurements are needed.}Theorem~\ref{thm:qutrits} requires infinitely many settings and three outcomes on each side. Even if just one party has a finite list of bases, one finite box suffices (Supplemental Material~\cite{sm}, Sec.~VI). If Alice's measurements have two outcomes and Bob measures in arbitrary bases, then again one finite box suffices. The reason is that only one row of Eq.~\eqref{eq:perm} is needed, and the protocol of Ref.~\cite{dsv} samples one row. On the other hand, a countable set of measurements is enough for Theorem~\ref{thm:qutrits}. The theorem holds for every dense set of bases, for example when each party applies a finite sequence of gates from a universal set and then measures in the computational basis. Moreover, for every bound on the number of boxes and on their alphabets, there exist a finite set of bases and an $\epsilon>0$ such that every protocol within this bound errs by at least $\epsilon$ for some pair of bases in the set (Supplemental Material~\cite{sm}, Sec.~V). Our proof gives no estimate of $\epsilon$.

Theorem~\ref{thm:qutrits} also concerns protocols with a fixed number of boxes. If the number of boxes may depend on the shared randomness, then PR boxes and their analogs with three outputs simulate $\ket{\Phi_3}$ exactly with a finite expected number of boxes (Supplemental Material~\cite{sm}, Sec.~VIII).

\pdfbookmark[1]{Discussion}{discussion}
\step{Discussion.}For two qutrits, a bounded message can simulate correlations that no bounded collection of finite nonsignaling boxes can reproduce. We do not know the smallest number of PR boxes for two qubits, and in particular whether two suffice, as Gisin asked~\cite{gisin}. Theorem~\ref{thm:qubits} does not cover measurements with more than two outcomes. For qutrits, our proof uses the equal Schmidt coefficients of $\ket{\Phi_3}$ when it derives the uniform marginals, and we do not know whether every pure state of Schmidt rank three rules out a fixed finite number of boxes. An interactive simulator accompanies the paper~\cite{simulator}.

\onecolumngrid
\clearpage
\pdfbookmark[0]{Supplemental Material}{supplement}
\setcounter{secnumdepth}{3}
\setcounter{equation}{0}
\setcounter{theorem}{0}
\setcounter{lemma}{0}
\renewcommand{\theHequation}{S\arabic{equation}}
\renewcommand{\theHtheorem}{S\arabic{theorem}}
\renewcommand{\theHlemma}{S\arabic{lemma}}%
\renewcommand{\thetheorem}{S\arabic{theorem}}
\renewcommand{\thelemma}{S\arabic{lemma}}
\renewcommand{\theproposition}{S\arabic{proposition}}
\renewcommand{\thecorollary}{S\arabic{corollary}}
\renewcommand{\theequation}{S\arabic{equation}}
\renewcommand{\bibnumfmt}[1]{[S#1]}
\renewcommand{\citenumfont}[1]{S#1}

\newcommand{\E}{\mathbb E}
\newcommand{\cP}{\mathcal P}
\newcommand{\cH}{\mathcal H}
\newcommand{\cD}{\mathcal D}
\newcommand{\loc}{\simeq}
\newcommand{\na}{\bar\alpha}
\newcommand{\nb}{\bar\beta}
\setlength{\emergencystretch}{1.5em}

\makeatletter
\let\thebibliography\NAT@thebibliography
\let\endthebibliography\endNAT@thebibliography
\let\NAT@bibsetnum\NATx@bibsetnum
\makeatother
\begin{center}
  \large\bfseries Supplemental Material
\end{center}

  Theorems~\ref{thm:qubits} and~\ref{thm:qutrits}, Lemma~\ref{lem:rare}, Table~\ref{tab:threshold} and Eqs.~\eqref{eq:pr}--\eqref{eq:perm} refer to the Letter.
 Sections~\ref{sec:reductions} and~\ref{sec:qubits} prove Theorem~1. Sections~\ref{sec:perm}--\ref{sec:dense} prove Theorem~2 in a stronger form (Theorem~\ref{thm:dense}). Sections~\ref{sec:restricted}--\ref{sec:expected} contain the further results that the Letter states. Section~\ref{sec:finite} treats qubits when the parties choose among finitely many measurements.

\section{Qubits: mixed states and measurements with two outcomes}\label{sec:reductions}

\emph{Pure states suffice.} Write a state $\rho$ of two qubits as a mixture $\sum_k p_k\ket{\psi_k}\bra{\psi_k}$. The parties use the shared randomness to select $k$ with probability $p_k$ and then simulate $\ket{\psi_k}$. By the Schmidt decomposition, $\ket{\psi_k}=(U_k\otimes V_k)(\cos\theta\ket{00}+\sin\theta\ket{11})$ for two unitaries $U_k,V_k$ and an angle $\theta\in[0,\pi/4]$. Alice replaces each measurement operator $E_a$ by $U_k^\dagger E_a U_k$, and Bob replaces $F_b$ by $V_k^\dagger F_b V_k$. For $\theta=0$ the state is a product state, and the parties sample their outcomes independently. So it suffices to simulate $\ket{\psi_\theta}=\cos\theta\ket{00}+\sin\theta\ket{11}$ with $0<\theta\le\pi/4$.

\emph{Measurements with two outcomes.} Let $\{M,I-M\}$ be a measurement on a qubit. Write $M=\mu_1\Pi+\mu_0(I-\Pi)$ with a projector $\Pi$ of rank one and $0\le\mu_0\le\mu_1\le1$. A party that is given this measurement runs the protocol for the projective measurement $\{\Pi,I-\Pi\}$. If the result is $\Pi$, the party announces the first outcome with probability $\mu_1$. If the result is $I-\Pi$, it announces the first outcome with probability $\mu_0$. The outcomes then have the distribution of $\{M,I-M\}$. So Theorem~1 extends to all local measurements with two outcomes.

\section{Qubits: proof of Theorem 1}\label{sec:qubits}

We use the notation of the Letter: the polar angles $\vartheta_A,\vartheta_B\in[0,\pi/2]$, the azimuths $\varphi_A,\varphi_B$, the numbers $u=\min(\vartheta_A,\vartheta_B)$, $v=\max(\vartheta_A,\vartheta_B)$, $\varphi=\varphi_A+\varphi_B$, and the function $w(\vartheta)=(1-\cos2\theta\cos\vartheta)/2$.

\subsection{The identity of Eq.~(3)}

Suppose that $\vartheta_A\le\vartheta_B$. The other case is the same with the parties exchanged. Alice's outcome $-1$ is the projection onto the state whose Bloch vector is opposite to her direction,
\begin{equation}
 \ket{a}=\sin\tfrac{\vartheta_A}{2}\ket0-e^{i\varphi_A}\cos\tfrac{\vartheta_A}{2}\ket1 .
\end{equation}
The vector $(\bra a\otimes I)\ket{\psi_\theta}=\cos\theta\sin\tfrac{\vartheta_A}{2}\ket0-e^{-i\varphi_A}\sin\theta\cos\tfrac{\vartheta_A}{2}\ket1$ has the squared norm
\begin{equation}
 \cos^2\theta\,\sin^2\tfrac{\vartheta_A}{2}+\sin^2\theta\,\cos^2\tfrac{\vartheta_A}{2}=w(\vartheta_A) .
\end{equation}
This is the probability that Alice obtains $-1$. Bob's qubit is then in a pure state. Its Bloch vector has the azimuth $\pi-\varphi_A$ and the polar angle $\pi-\chi$, where
\begin{equation}
 \tan\frac{\chi}{2}=\frac{\tan(\vartheta_A/2)}{\tan\theta} . \label{eq:chi}
\end{equation}
Bob's outcome $-1$ is the projection onto the state whose Bloch vector has the polar angle $\pi-\vartheta_B$ and the azimuth $\varphi_B+\pi$. The scalar product of the two Bloch vectors is
\begin{equation}
 \cos\chi\cos\vartheta_B+\sin\chi\sin\vartheta_B\cos(\varphi_A+\varphi_B) ,
\end{equation}
so Bob obtains $-1$ with the conditional probability $[1+\cos\chi\cos v+\sin\chi\sin v\cos\varphi]/2$. Multiplying by $w(u)$ gives Eq.~(3).

First, $w$ is nondecreasing on $[0,\pi/2]$ since $\cos2\theta\ge0$. In Step~1 of the Letter the smaller probability is therefore $w(u)\le1/2$. Second, by Eq.~\eqref{eq:chi}, $\chi$ is an increasing function $\chi(u)$ of $u$, and $\chi(u)\ge u$ because $\tan\theta\le1$. Its inverse is
\begin{equation}
 \chi^{-1}(c)=2\arctan\bigl(\tan\theta\,\tan\tfrac c2\bigr)\le c ,\qquad 0\le c<\pi . \label{eq:chiinv}
\end{equation}
We use the same formula for $\chi$ on $[0,\pi)$ and set $\chi^{-1}(\pi)=\pi$ by continuity. Third, the comparison $\chi\ge c$ is the comparison $u\ge\chi^{-1}(c)$.

\subsection{One PR box for the azimuths}

Let $\vec a=(\cos\varphi_A,\sin\varphi_A,0)$ and $\vec b=(\cos\varphi_B,-\sin\varphi_B,0)$, so that $\vec a\cdot\vec b=\cos\varphi$. Let $\vec\lambda_1,\vec\lambda_2$ be shared independent uniform points of the unit sphere, let $\vec\lambda_\pm=\vec\lambda_1\pm\vec\lambda_2$, and let $\operatorname{sg}(t)=1$ for $t\ge0$ and $\operatorname{sg}(t)=0$ otherwise. Define the bits
\begin{equation}
 a_0=\operatorname{sg}(\vec a\cdot\vec\lambda_1),\quad x_0=a_0\oplus\operatorname{sg}(\vec a\cdot\vec\lambda_2),\qquad
 b_0=\operatorname{sg}(\vec b\cdot\vec\lambda_+),\quad y_0=b_0\oplus\operatorname{sg}(\vec b\cdot\vec\lambda_-) .
\end{equation}
Cerf, Gisin, Massar, and Popescu~\cite{s-cgmp} show that the bit
\begin{equation}
 C=a_0\oplus b_0\oplus x_0y_0 \qquad\text{satisfies}\qquad \E\,(-1)^C=\vec a\cdot\vec b=\cos\varphi . \label{eq:cgmp}
\end{equation}
(Their outputs $A$ and $B$ satisfy $A\oplus B=C\oplus1$ and have the singlet correlation $-\vec a\cdot\vec b$.) Alice enters $x_0$ into a PR box and Bob enters $y_0$. With the outputs $a$ and $b$ of the box, Alice holds $c_A=a_0\oplus a$ and Bob holds $c_B=b_0\oplus b$, and $c_A\oplus c_B=C$.

\subsection{The sampling rule}

The parties share a uniform bit that sets $(\xi,\eta)=(\chi,v)$ or $(\xi,\eta)=(v,\chi)$, two numbers $R,V$ that are uniform in $[0,1]$, and a uniform bit $D$. All of these are independent of each other, of $\vec\lambda_1,\vec\lambda_2$ and of the box. The rule of the Letter is
\begin{equation}
 G=\begin{cases}
 C\oplus D\,\bigl[\sin\eta<V\sqrt R\,\bigr] & \text{if } \sin\xi\ge\sqrt R,\\[2pt]
 [\cos\chi<0]\ \text{ replaced by a uniform bit when } |\cos\eta|<V\sqrt{1-R} & \text{if } \sin\xi<\sqrt R .
 \end{cases} \label{eq:rule}
\end{equation}
Here $[\,\cdot\,]$ is $1$ if the statement holds and $0$ otherwise. In the first line, adding $D$ replaces $C$ by a uniform bit. In the second line, we use $D$ for the replacement in the following way. If $(\xi,\eta)=(v,\chi)$, the replaced bit is $D$. If $(\xi,\eta)=(\chi,v)$, the replaced bit is $[\cos\chi<0]\oplus D\oplus1$.

\begin{lemma}\label{lem:rule}
The bit $G$ of Eq.~\eqref{eq:rule} satisfies $\E\,(-1)^G=\cos\chi\cos v+\sin\chi\sin v\cos\varphi$.
\end{lemma}

\begin{proof}
A uniform bit contributes zero to $\E\,(-1)^G$. So the first line contributes $\cos\varphi$ times the probability $p_1$ that $\sin\xi\ge\sqrt R$ and $\sin\eta\ge V\sqrt R$. For fixed $(\xi,\eta)$,
\begin{equation}
 p_1=\int_0^{\sin^2\xi}\min\Bigl(1,\frac{\sin\eta}{\sqrt r}\Bigr)dr
 =\sin^2\xi-\bigl[\max(\sin\xi-\sin\eta,0)\bigr]^2 ,
\end{equation}
because $\int_{y^2}^{x^2}(1-y/\sqrt r)\,dr=(x-y)^2$ for $0\le y\le x$. The average of $p_1$ over the two orders is
\begin{equation}
 \tfrac12\bigl[\sin^2\chi+\sin^2v-(\sin\chi-\sin v)^2\bigr]=\sin\chi\sin v .
\end{equation}
In the second line, $1-R$ is uniform in $[0,1]$, and the condition $\sin\xi<\sqrt R$ is $|\cos\xi|>\sqrt{1-R}$. The same computation with $|\cos\xi|$ and $|\cos\eta|$ shows that the second line applies without replacement with probability $|\cos\chi|\,|\cos v|=|\cos\chi|\cos v$ on average. In this event $(-1)^G$ is the sign of $\cos\chi$. The two contributions add up to the claim.
\end{proof}

With Lemma~\ref{lem:rule}, Steps~1 and~2 of the Letter give the marginals $w(\vartheta_A)$, $w(\vartheta_B)$ and the probability $2w(u)\cdot\Pr[G=0]/2=P(-1,-1)$ of Eq.~(3). It remains to show that the parties can obtain bits $g_A$ and $g_B$ with $g_A\oplus g_B=G$ from five PR boxes, or from seven PR boxes in parallel.

\subsection{Products and PR boxes}

We write $Y\loc Y'$ for two bits if $Y\oplus Y'=y_A\oplus y_B$, where Alice can compute $y_A$ and Bob can compute $y_B$. A bit that one party can compute is called a bit \emph{of} that party.

\begin{lemma}[van Dam~\cite{s-vandam}]\label{lem:products}
Suppose that $G\loc\bigoplus_{k=1}^n x_ky_k$, where every $x_k$ is a bit of Alice and every $y_k$ is a bit of Bob. Then $n$ PR boxes give the parties bits $g_A,g_B$ with $g_A\oplus g_B=G$. If no $x_k$ or $y_k$ depends on an output of these boxes, the boxes are used in parallel.
\end{lemma}

\begin{proof}
For each $k$, the parties enter $x_k$ and $y_k$ into a box and obtain $a_k\oplus b_k=x_ky_k$. Alice adds all $a_k$ to her local bit and Bob adds all $b_k$ to his.
\end{proof}

Products with a common factor need one box, because $xy\oplus xy'=x(y\oplus y')$. The next lemma uses the output of one box in the inputs of others.

\begin{lemma}\label{lem:adaptive}
Let $x,x',x'',p$ be bits of Alice and $y,y',y'',q$ be bits of Bob. Then four PR boxes give the parties bits $g_A,g_B$ with
\begin{equation}
 g_A\oplus g_B=(x\oplus y)\,pq\;\oplus\;xy'\;\oplus\;x'y\;\oplus\;x''y'' .
\end{equation}
\end{lemma}

\begin{proof}
A first box with the inputs $p$ and $q$ gives $r_A\oplus r_B=pq$, where Alice holds $r_A$ and Bob holds $r_B$. Then $(x\oplus y)pq=xr_A\oplus yr_B\oplus xr_B\oplus r_Ay$. Alice can compute $xr_A$ and Bob can compute $yr_B$. So the expression is $\loc x(r_B\oplus y')\oplus(r_A\oplus x')y\oplus x''y''$, and Lemma~\ref{lem:products} applies with three more boxes.
\end{proof}

For a number $\tau\ge0$ we define the \emph{threshold bits}
\begin{equation}
 \alpha_\tau=[\vartheta_A\ge\tau],\qquad \beta_\tau=[\vartheta_B\ge\tau],\qquad \na_\tau=1\oplus\alpha_\tau,\qquad \nb_\tau=1\oplus\beta_\tau .
\end{equation}
Alice can compute $\alpha_\tau$ and Bob can compute $\beta_\tau$ when $\tau$ is a function of the shared randomness. As in Eq.~(6),
\begin{equation}
 [u\ge\tau]=\alpha_\tau\beta_\tau,\qquad [v<\tau]=\na_\tau\nb_\tau,\qquad \alpha_\sigma\alpha_\tau=\alpha_{\max(\sigma,\tau)} . \label{eq:thr}
\end{equation}
For each fixed pair of measurement settings, equality with any of the random thresholds below has probability zero.

\subsection{Five boxes: the order \texorpdfstring{$(\xi,\eta)=(v,\chi)$}{(ξ, η) = (v, χ)}}

The parties first use one box to obtain $c_A$ and $c_B$. We show that four more boxes suffice, in parallel. Let
\begin{equation}
 \tau_b=\arcsin\sqrt R,\qquad \tau_\ell=\chi^{-1}\bigl(\arcsin(V\sqrt R)\bigr),\qquad \tau_h=\chi^{-1}\bigl(\pi-\arcsin(V\sqrt R)\bigr),
\end{equation}
and write $\alpha_b,\alpha_\ell,\alpha_h$ for the corresponding threshold bits of Alice, and $\beta_b,\beta_\ell,\beta_h$ for those of Bob. Then $[\sin v\ge\sqrt R]=[v\ge\tau_b]$ and $[\sin\chi\ge V\sqrt R]=[\tau_\ell\le u<\tau_h]$. By Eq.~\eqref{eq:chiinv}, $\tau_\ell\le\tau_b$. In the second line of Eq.~\eqref{eq:rule}, the result is $0$ if $\chi<\arccos(V\sqrt{1-R})$, it is $1$ if $\chi>\pi-\arccos(V\sqrt{1-R})$, and it is $D$ in between. So the result is $[u\ge\tau_c]$, where
\begin{equation}
 \tau_c=\chi^{-1}\bigl(\arccos(V\sqrt{1-R})\bigr)\ \text{ if } D=1,\qquad
 \tau_c=\chi^{-1}\bigl(\pi-\arccos(V\sqrt{1-R})\bigr)\ \text{ if } D=0 .
\end{equation}
With $s=[v\ge\tau_b]$ the rule reads
\begin{equation}
 G=s\,C\;\oplus\;D\,s\,\bigl([u<\tau_\ell]\oplus[u\ge\tau_h]\bigr)\;\oplus\;(1\oplus s)\,[u\ge\tau_c] . \label{eq:G1}
\end{equation}
We call a product of a bit of Alice and a bit of Bob \emph{absorbed} if one of its factors is $\alpha_b$ or $\beta_b$. All absorbed products together need two boxes: one box for $\alpha_b$ times the sum of its partners, and one for $\beta_b$ times the sum of its partners. We go through the terms of Eq.~\eqref{eq:G1}.

(i) Since $s=\alpha_b\oplus\beta_b\oplus\alpha_b\beta_b$ and $C=c_A\oplus c_B$, we have $s\,C\loc\alpha_b\,(c_B\oplus\beta_bc_B)\oplus(c_A\oplus\alpha_bc_A)\,\beta_b$. Both products are absorbed.

(ii) The event $v\ge\tau_b$ and $u<\tau_\ell$ occurs when one angle is below $\tau_\ell$ and the other is at least $\tau_b$, because $\tau_\ell\le\tau_b$. So $s\,[u<\tau_\ell]=\na_\ell\beta_b\oplus\alpha_b\nb_\ell$, and both products are absorbed.

(iii) If $\tau_h\le\tau_b$, then in the same way $s\,[u\ge\tau_h]=s\oplus\na_h\beta_b\oplus\alpha_b\nb_h$, and $s\loc\alpha_b\beta_b$. All of these products are absorbed. If $\tau_h>\tau_b$, then $u\ge\tau_h$ implies $v\ge\tau_b$, and $s\,[u\ge\tau_h]=\alpha_h\beta_h$. This is one further product.

(iv) By Eq.~\eqref{eq:thr}, $(1\oplus s)[u\ge\tau_c]=(\na_b\alpha_c)(\nb_b\beta_c)$. This is one further product.

In total, $G$ is $\loc$ a sum of at most four products, none of which depends on an output of these boxes. By Lemma~\ref{lem:products}, four boxes in parallel suffice after the first box.

\subsection{Five boxes: the order \texorpdfstring{$(\xi,\eta)=(\chi,v)$}{(ξ, η) = (χ, v)}}

Now let
\begin{equation}
 \tau_\ell=\chi^{-1}\bigl(\arcsin\sqrt R\bigr),\qquad \tau_h=\chi^{-1}\bigl(\pi-\arcsin\sqrt R\bigr),\qquad \tau_c=\arcsin(V\sqrt R),\qquad \tau_c'=\arccos(V\sqrt{1-R}) .
\end{equation}
Each party computes which of the three intervals $[0,\tau_\ell)$, $[\tau_\ell,\tau_h)$, $[\tau_h,\pi)$ contains its angle. The last interval is never used if $\tau_h>\pi/2$. Let
\begin{equation}
 m_A=[\tau_\ell\le\vartheta_A<\tau_h],\quad t_A=[\vartheta_A\ge\tau_h],\qquad m_B=[\tau_\ell\le\vartheta_B<\tau_h],\quad t_B=[\vartheta_B\ge\tau_h] ,
\end{equation}
so that $m_At_A=m_Bt_B=0$. The first line of Eq.~\eqref{eq:rule} applies when $s=[\tau_\ell\le u<\tau_h]=1$, and
\begin{equation}
 s=m_Am_B\oplus m_At_B\oplus t_Am_B .
\end{equation}
If $s=0$, then $\cos\chi<0$ exactly when $u\ge\tau_h$, that is, when $t_At_B=1$. So the rule reads
\begin{equation}
 G=G_0\oplus F,\qquad G_0=s\,C\oplus t_At_B,\qquad
 F=\begin{cases} s\,[v<\tau_c] & \text{if } D=1,\\ (1\oplus s)\,[v\ge\tau_c'] & \text{if } D=0 .\end{cases} \label{eq:G2}
\end{equation}
After the first box, the parties hold $c_A$ and $c_B$, and
\begin{equation}
 G_0= m_A\cdot c_B(m_B\oplus t_B)\;\oplus\;t_A\cdot(c_Bm_B\oplus t_B)\;\oplus\;c_A(m_A\oplus t_A)\cdot m_B\;\oplus\;c_Am_A\cdot t_B . \label{eq:G0}
\end{equation}
These are four products. We now call a product \emph{absorbed} if one of its factors is $m_A$, $t_A$, $m_B$ or $t_B$. All absorbed products together need four boxes. We go through the cases for $F$.

\emph{$D=1$ and $\tau_c\le\tau_\ell$.} Then $s=1$ implies $v\ge u\ge\tau_c$, so $F=0$.

\emph{$D=1$ and $\tau_c\ge\tau_h$.} Then $F=m_Am_B\oplus m_A\cdot t_B\nb_c\oplus t_A\na_c\cdot m_B$, which is absorbed.

\emph{$D=0$ and $\tau_c'\le\tau_h$.} We have $\tau_c'\ge\arcsin\sqrt R\ge\tau_\ell$ by Eq.~\eqref{eq:chiinv}. Let $q_A=[\vartheta_A\ge\tau_c']$ and $q_B=[\vartheta_B\ge\tau_c']$. The event $s=0$ and $v\ge\tau_c'$ occurs when both angles are at least $\tau_h$, or when one angle is below $\tau_\ell$ and the other is at least $\tau_c'$. So $F=t_At_B\oplus(1\oplus m_A\oplus t_A)q_B\oplus q_A(1\oplus m_B\oplus t_B)$, which is $\loc$ a sum of absorbed products.

In these three cases, four boxes in parallel suffice after the first box. Two cases remain. In each of them $F$ contains one product that is not absorbed, and we use Lemma~\ref{lem:adaptive}.

\emph{Case (a): $D=1$ and $\tau_\ell<\tau_c<\tau_h$.} Let $z_A=[\tau_\ell\le\vartheta_A<\tau_c]$ and $z_B=[\tau_\ell\le\vartheta_B<\tau_c]$. Then $F=z_Az_B$, and $z_Am_A=z_A$, $z_At_A=0$, and likewise for Bob. We claim that
\begin{equation}
 G_0\oplus z_Az_B=(m_A\oplus m_B)\,pq\;\oplus\;m_A\cdot c_B(m_B\oplus t_B)\;\oplus\;c_A(m_A\oplus t_A)\cdot m_B\;\oplus\;(z_A\oplus t_A)(z_B\oplus t_B) , \label{eq:casea}
\end{equation}
where $p=c_Am_A\oplus z_A\oplus t_A$ is a bit of Alice and $q=c_Bm_B\oplus z_B\oplus t_B$ is a bit of Bob. This has the form of Lemma~\ref{lem:adaptive}. To verify Eq.~\eqref{eq:casea}, note that $m_Ap=c_Am_A\oplus z_A$ and $m_Bq=c_Bm_B\oplus z_B$. Hence
\begin{equation}
 (m_A\oplus m_B)\,pq=(c_Am_A\oplus z_A)\,t_B\oplus t_A\,(c_Bm_B\oplus z_B) ,
\end{equation}
because the term $(c_Am_A\oplus z_A)(c_Bm_B\oplus z_B)$ occurs twice. Expanding the last product of Eq.~\eqref{eq:casea}, the terms $z_At_B$ and $t_Az_B$ cancel, and what remains is the right-hand side of Eq.~\eqref{eq:G0} plus $z_Az_B$.

\emph{Case (b): $D=0$ and $\tau_c'>\tau_h$.} Let $q_A=[\vartheta_A\ge\tau_c']$ and $q_B=[\vartheta_B\ge\tau_c']$. Now $q_At_A=q_A$ and $q_Am_A=0$, and likewise for Bob. The event $s=0$ and $v\ge\tau_c'$ gives
\begin{equation}
 F=q_A\oplus q_B\oplus q_Am_B\oplus m_Aq_B\oplus q_Aq_B .
\end{equation}
We claim that
\begin{equation}
 G_0\oplus F=q_A\oplus q_B\;\oplus\;(m_A\oplus y)\,pq\;\oplus\;m_A\,y'\;\oplus\;x'\,y\;\oplus\;x''y'' , \label{eq:caseb}
\end{equation}
with the bits of Alice $p=m_A\oplus c_Am_A\oplus c_At_A$, $x'=c_Am_A\oplus t_A\oplus c_At_A$, $x''=c_At_A\oplus q_A$, and the bits of Bob $y=c_Bm_B\oplus t_B$, $q=m_B\oplus t_B\oplus q_B$, $y'=c_Bt_B\oplus m_B\oplus q_B$, $y''=m_B\oplus q_B$. This again has the form of Lemma~\ref{lem:adaptive}. To verify Eq.~\eqref{eq:caseb}, we use $m_Ap=m_A\oplus c_Am_A$ and $yq=c_Bm_B\oplus t_B\oplus q_B$, and we collect, on the right-hand side, the coefficient of each monomial of Alice:
\begin{equation}
\begin{array}{ll}
 m_A: & (m_B\oplus t_B\oplus q_B)\oplus(c_Bm_B\oplus t_B\oplus q_B)\oplus(c_Bt_B\oplus m_B\oplus q_B)=c_Bm_B\oplus c_Bt_B\oplus q_B,\\
 c_Am_A: & (m_B\oplus t_B\oplus q_B)\oplus(c_Bm_B\oplus t_B\oplus q_B)\oplus(c_Bm_B\oplus t_B)=m_B\oplus t_B,\\
 t_A: & c_Bm_B\oplus t_B,\\
 c_At_A: & (c_Bm_B\oplus t_B\oplus q_B)\oplus(c_Bm_B\oplus t_B)\oplus(m_B\oplus q_B)=m_B,\\
 q_A: & 1\oplus m_B\oplus q_B .
\end{array}
\end{equation}
The same coefficients occur in $G_0\oplus F$, by Eq.~\eqref{eq:G0} and the formula for $F$. The remaining term $q_B$ also agrees.

In both cases, Lemma~\ref{lem:adaptive} gives $g_A$ and $g_B$ with four boxes after the first box. In total, the protocol uses five PR boxes in at most three rounds: the box for $C$, then the box with the inputs $p$ and $q$, then three boxes in parallel. This proves the first claim of Theorem~1.

\subsection{Seven boxes in parallel}

In the parallel protocol, no input may depend on an output. We insert $C=a_0\oplus b_0\oplus x_0y_0$ from Eq.~\eqref{eq:cgmp} into the rule and expand $G$ into monomials. By Lemma~\ref{lem:products}, the number of boxes is at most the number of different bits of Alice that occur as her factor in a product with a bit of Bob.

\emph{The order $(\chi,v)$.} Here $s=\alpha_\ell\beta_\ell\oplus\alpha_h\beta_h$ and $G=s\,(a_0\oplus b_0\oplus x_0y_0)\oplus\alpha_h\beta_h\oplus F$. The first term gives the factors $\alpha_\ell a_0$, $\alpha_\ell$, $\alpha_\ell x_0$, $\alpha_ha_0$, $\alpha_h$ and $\alpha_hx_0$ of Alice. The bit $F$ of Eq.~\eqref{eq:G2} is a polynomial in the threshold bits for $\tau_\ell$, $\tau_h$ and one further threshold ($\tau_c$ or $\tau_c'$). By Eq.~\eqref{eq:thr}, a product of threshold bits of Alice is a threshold bit of Alice. So $F$ adds at most one factor, $\alpha_{\tau_c}$ or $\alpha_{\tau_c'}$. These are at most seven factors.

\emph{The order $(v,\chi)$.} Here $s=\alpha_b\oplus\beta_b\oplus\alpha_b\beta_b$, and
\begin{equation}
 s\,C\loc\alpha_b\cdot(b_0\oplus\beta_bb_0)\;\oplus\;\alpha_bx_0\cdot(y_0\oplus\beta_by_0)\;\oplus\;\na_ba_0\cdot\beta_b\;\oplus\;x_0\cdot\beta_by_0 ,
\end{equation}
which gives four factors of Alice. The other terms of Eq.~\eqref{eq:G1} are polynomials in the threshold bits for $\tau_b,\tau_\ell,\tau_h,\tau_c$. They add at most the three factors $\alpha_\ell,\alpha_h,\alpha_c$. These are again at most seven factors. This proves the second claim of Theorem~1. \hfill$\square$

The supplemental script \texttt{check\_qubit\_protocol.py} checks Eq.~(3), Lemma~\ref{lem:rule}, Eqs.~\eqref{eq:casea} and~\eqref{eq:caseb} and the two box counts numerically.

\section{Qutrits: from boxes to permutations}\label{sec:perm}

This section gives the details of Step~1 of the proof of Theorem~2. We allow a slightly more general model, which Sec.~\ref{sec:dense} needs: the $n$ boxes may depend on the shared randomness $\lambda$, and only the number $n$ and a bound $K$ on the sizes of all input and output alphabets are fixed. Conditional on $\lambda$, the boxes are independent. There are then finitely many deterministic strategies for each party. Let $\sigma(E,\lambda)$ be Alice's strategy for the basis $E$ and $\omega(F,\lambda)$ be Bob's strategy for the basis $F$. We assume only that these are measurable functions of $\lambda$ for each fixed basis.

\emph{The conditional distribution.} Fix $\lambda$ and a pair of strategies $(\sigma,\omega)$. A \emph{transcript} of a party lists its inputs and outputs for the $n$ boxes (a party that does not query a box enters a fixed input and ignores the output). A pair of transcripts that is consistent with the strategies has the probability $\prod_{k=1}^nP_k(a_k,b_k|x_k,y_k)$, where $P_k$ is the $k$th box. Fix Alice's transcript and sum over Bob's transcripts, starting with the output of the box that Bob queries last. This sum replaces the factor of that box by its marginal $P_k(a_k|x_k)$, which does not depend on Bob's input. Continuing backwards through Bob's queries, we obtain $\prod_kP_k(a_k|x_k)$. So the probabilities add up to one, and the distribution of Alice's transcript depends only on $\sigma$ and $\lambda$. The parties may query the boxes in different orders. Let $P_{\sigma\omega}^\lambda(i,j)$ be the resulting distribution of the outcomes, $p_i(\sigma,\lambda)$ be Alice's marginal, and $p'_j(\omega,\lambda)$ be Bob's marginal.

\emph{Uniform marginals.} Fix bases $E,F$ and outcomes $i,j$. For every $\lambda$, the difference $|p_i-p'_j|$ is at most the probability that exactly one of the events ``Alice announces $i$'' and ``Bob announces $j$'' occurs. Averaging over $\lambda$ and using Eq.~(7),
\begin{equation}
 \E_\lambda\bigl|p_i(\sigma(E,\lambda),\lambda)-p'_j(\omega(F,\lambda),\lambda)\bigr|\le\tfrac23\bigl(1-|\braket{e_i}{f_j}|^2\bigr)=\tfrac23\sin^2\delta , \label{eq:chain}
\end{equation}
where $\delta$ is the angle between the rays $e_i$ and $f_j$. Now fix $E$ and $i\ne j$, and an even number $N$. Let $r_k=\cos(k\pi/2N)\,e_i+\sin(k\pi/2N)\,e_j$ for $k=0,\dots,N$. Consecutive rays are at the angle $\pi/2N$, and $r_0=e_i$, $r_N=e_j$. For odd $k$ choose a basis for Bob that contains $r_k$, and for even $k$ with $0<k<N$ choose a basis for Alice that contains $r_k$. Alice's basis for $k=0$ and for $k=N$ is $E$. Applying Eq.~\eqref{eq:chain} to each pair of consecutive rays and using the triangle inequality,
\begin{equation}
 \E_\lambda\bigl|p_i(\sigma(E,\lambda),\lambda)-p_j(\sigma(E,\lambda),\lambda)\bigr|\le\tfrac{2N}{3}\sin^2\frac{\pi}{2N}\longrightarrow0\qquad(N\to\infty) .
\end{equation}
This is the chained argument of Barrett, Kent, and Pironio~\cite{s-bkp}. So for each basis $E$, Alice's strategy $\sigma(E,\lambda)$ has the uniform marginal for almost every $\lambda$. The same holds for Bob. If the protocol is given only on a dense set of bases, we choose the intermediate bases in this set, with rays at most $1/N^2$ away from the rays $r_k$. The bound changes by a factor that tends to one.

\emph{Permutations.} Call $\lambda$ and a pair $(\sigma,\omega)$ \emph{regular} if both marginals of $P^\lambda_{\sigma\omega}$ are uniform. Then $3P^\lambda_{\sigma\omega}$ is doubly stochastic, and by the Birkhoff-von Neumann theorem~\cite{s-hj} it is a mixture of permutation matrices. We extend $\lambda$ by independent random variables that select, for every regular pair, a permutation $\pi_{\sigma\omega}$ with the weights of this mixture (chosen measurably in $\lambda$; an explicit choice for $3\times3$ matrices is Eq.~\eqref{eq:weights}). For the other pairs let $\pi_{\sigma\omega}$ be the identity. For each fixed $(E,F)$ the pair of strategies is regular with probability one, and therefore
\begin{equation}
 \Pr_\lambda\bigl[\pi_{\sigma(E,\lambda)\,\omega(F,\lambda)}(i)=j\bigr]=3\,\E_\lambda P^\lambda_{\sigma(E,\lambda)\,\omega(F,\lambda)}(i,j)=|\braket{e_i}{f_j}|^2 . \label{eq:permS}
\end{equation}
This is Eq.~(8).

\section{Qutrits: proof of Lemma 1}\label{sec:lemma}

We identify a ray in $\mathbb C^3$ with a unit vector up to phase and write $\mu$ for the uniform probability measure on rays. A \emph{uniform frame} $(x,z)$ consists of the first two columns of a Haar-distributed unitary. We use the vectors themselves in linear combinations and their rays as arguments of functions on rays. For a uniform frame and an angle $\delta$ let
\begin{equation}
 x_\delta=\cos\delta\,x+\sin\delta\,z .
\end{equation}
Then $(x,z)$ is a uniformly random pair of orthogonal rays, and $(x,x_\delta)$ is a uniformly random pair of rays at the angle $\delta$. The distribution of each of these pairs is symmetric under the exchange of its two rays. For a bounded measurable function $h$ of rays let
\begin{equation}
 (Th)(x)=\E\bigl[h(z)\,\big|\,x\bigr] ,
\end{equation}
the average of $h$ over the rays orthogonal to $x$.

\begin{lemma}\label{lem:smooth}
Let $h$ be a measurable function of rays with $0\le h\le1$, and let $\bar h=Th$. For a uniform frame $(x,z)$ and all $\delta$,
\begin{equation}
 \E\bigl[(\bar h(x_\delta)-\bar h(x))^2\bigr]\le4\delta^2 ,\qquad\text{and}\qquad
 \E\bigl[\,[\bar h(x)=0]\;\bar h(x_\delta)^2\bigr]=o(\delta^2)\quad(\delta\to0) . \label{eq:smooth}
\end{equation}
\end{lemma}

\begin{proof}
\emph{Polynomials.} Let $\cP_k$ be the space of functions $x\mapsto P(x,\bar x)$ of rays, where $P$ is a polynomial that is homogeneous of degree $k$ in the coordinates of $x$ and of degree $k$ in their complex conjugates. Since $\|x\|=1$, $\cP_{k-1}\subseteq\cP_k$. By polarization, $\cP_k$ is spanned by the functions $x\mapsto|\braket{x}{w}|^{2k}$ with unit vectors $w$. The union of the spaces $\cP_k$ is an algebra that separates rays, so it is dense in $L^2(\mu)$ by the Stone-Weierstrass theorem. Let $\cH_k$ be the orthogonal complement of $\cP_{k-1}$ in $\cP_k$ (with $\cP_{-1}=0$). Then $L^2(\mu)$ is the orthogonal direct sum of the spaces $\cH_k$, and we write $h=\sum_kh_k$ with $h_k\in\cH_k$.

\emph{Averages at a fixed angle.} Let $(S_\delta g)(x)=\E[g(x_\delta)|x]$. The operator $S_\delta$ is self-adjoint on $L^2(\mu)$, because the pair $(x,x_\delta)$ is symmetric, and $T=S_{\pi/2}$. Fix a unit vector $w$ and let $r=|\braket xw|^2$. We have $\braket{w}{x_\delta}=\cos\delta\braket wx+\sin\delta\braket wz$. The phase of $z$ is uniform, and $|\braket wz|^2=(1-r)\,\beta$, where $\beta$ is the squared modulus of a coordinate of a uniform unit vector in $\mathbb C^2$. This $\beta$ is uniform in $[0,1]$, so $\E\beta^j=1/(j+1)$. Averaging first over the phase and then over $\beta$,
\begin{equation}
 S_\delta\bigl(r^k\bigr)=\sum_{j=0}^k\binom kj^{2}\frac{(r\cos^2\delta)^{k-j}\,\bigl((1-r)\sin^2\delta\bigr)^j}{j+1} . \label{eq:Sdelta}
\end{equation}
This is a polynomial of degree at most $k$ in $r$. So $S_\delta$ maps $\cP_k$ into $\cP_k$. Since it is self-adjoint, it maps each $\cH_k$ into itself. For $\delta=\pi/2$, Eq.~\eqref{eq:Sdelta} reads $T(r^k)=(1-r)^k/(k+1)$, which equals $(-1)^kr^k/(k+1)$ plus an element of $\cP_{k-1}$. Every $g\in\cH_k$ is a combination of functions $r^k$ for different $w$. Hence the function $Tg-(-1)^kg/(k+1)$ lies in $\cH_k\cap\cP_{k-1}=\{0\}$, that is,
\begin{equation}
 Tg=\frac{(-1)^k}{k+1}\,g\qquad\text{for } g\in\cH_k . \label{eq:eigen}
\end{equation}
(These are the values at orthogonality of the zonal functions of the complex projective plane; compare Proposition~B.3 of Ref.~\cite{s-dsv} and the last subsection of its Appendix~B, where the eigenvalue in $\mathbb C^d$ is $(-1)^k/\binom{k+d-2}{k}$.)

\emph{One derivative.} Let $g\in\cP_k$ be real. For a fixed frame, $s\mapsto g(x_s)$ is a trigonometric polynomial of degree at most $2k$. By Parseval's identity, the mean of the square of its derivative over a period is at most $4k^2$ times the mean of its square. The map $(x,z)\mapsto(x_s,-\sin s\,x+\cos s\,z)$ preserves the distribution of the frame, so $\E[(\tfrac{d}{ds}g(x_s))^2]$ does not depend on $s$, and $\E[g(x_s)^2]=\|g\|^2$ for all $s$. Hence $\E[(\tfrac{d}{ds}g(x_s))^2]\le4k^2\|g\|^2$ for every $s$. Integrating the derivative from $0$ to $\delta$ gives
\begin{equation}
 \E\bigl[(g(x_\delta)-g(x))^2\bigr]\le4k^2\delta^2\|g\|^2 . \label{eq:bernstein}
\end{equation}

\emph{The first bound.} Let $\bar h_k=Th_k=(-1)^kh_k/(k+1)$. For $k\ne l$, the differences $\bar h_k(x_\delta)-\bar h_k(x)$ and $\bar h_l(x_\delta)-\bar h_l(x)$ are orthogonal, because $S_\delta$ maps $\cH_k$ into itself. So by Eq.~\eqref{eq:bernstein},
\begin{equation}
 \E\bigl[(\bar h(x_\delta)-\bar h(x))^2\bigr]=\sum_k\E\bigl[(\bar h_k(x_\delta)-\bar h_k(x))^2\bigr]\le\delta^2\sum_k\frac{4k^2}{(k+1)^2}\|h_k\|^2\le4\delta^2\|h\|^2\le4\delta^2 . \label{eq:firstbound}
\end{equation}

\emph{The second bound.} Let $Q_\delta=[\bar h(x_\delta)-\bar h(x)]/\delta$ for $\delta\ne0$, a function of the frame. For the finite sum $\bar h^{(K)}=\sum_{k\le K}\bar h_k$, which is a polynomial, the corresponding quotient converges uniformly, as $\delta\to0$ from either side, to the derivative of $\bar h^{(K)}(x_s)$ at $s=0$. By Eq.~\eqref{eq:firstbound} applied to the tail, $Q_\delta$ differs from the quotient of $\bar h^{(K)}$ by at most $2(\sum_{k>K}\|h_k\|^2)^{1/2}$ in $L^2$, for all $\delta$. So $Q_\delta$ converges in $L^2$ to one function $Q$ as $\delta\to0$ from either side. Now $\bar h\ge0$. On the event $\bar h(x)=0$ we therefore have $Q_\delta\ge0$ for $\delta>0$ and $Q_\delta\le0$ for $\delta<0$. So $Q=0$ almost everywhere on this event, and
\begin{equation}
 \E\bigl[\,[\bar h(x)=0]\;\bar h(x_\delta)^2\bigr]=\delta^2\,\E\bigl[\,[\bar h(x)=0]\,Q_\delta^2\bigr]=o(\delta^2) .
\end{equation}
\end{proof}

We now prove Lemma~1 in the following form, which covers functions with values in $[0,1]$. Lemma~1 is the case in which $A$ and $B$ are the indicator functions of the sets $\mathcal A$ and $\mathcal B$. A basis is an ordered triple of orthogonal rays.

\begin{lemma}\label{lem:rareS}
Let $A$ and $B$ be measurable functions of bases with values in $[0,1]$, and let $i,j\in\{1,2\}$. Suppose that $\E[A(E)B(F)]=0$ when $(E,F)$ is a random completion of a uniformly random pair of orthogonal rays $e_i\perp f_0$, and also when it is a random completion of a uniformly random pair $e_0\perp f_j$. Let $(E,F)$ be a random completion of a uniformly random pair of rays $e_0,f_0$ at the angle $\delta$. Then $\E[A(E)B(F)]\le4\delta^2$, and $\E[A(E)B(F)]=o(\delta^2)$ as $\delta\to0$.
\end{lemma}

\begin{proof}
For a ray $x$ let $a_0(x)=\E[A(E)|e_0=x]$ and $a_i(x)=\E[A(E)|e_i=x]$, where the other two rays of $E$ are a uniformly random completion. Define $b_0$ and $b_j$ in the same way from $B$. Let
\begin{equation}
 h_A=[a_i>0],\qquad h_B=[b_j>0],\qquad \bar h_A=Th_A,\qquad \bar h_B=Th_B .
\end{equation}
Two orthogonal rays determine a basis. Let $k(x,z)=A(E)$ for the basis with $e_0=x$ and $e_i=z$. Then $a_0(x)$ is the average of $k(x,z)$ over the rays $z\perp x$, and $a_i(z)$ is the average of $k(x,z)$ over the rays $x\perp z$. If $a_i(z)=0$, then $k(x,z)=0$ for almost every $x\perp z$. So $k(x,z)\le h_A(z)$ for almost every orthogonal pair, and averaging over $z$ gives $a_0\le\bar h_A$ almost everywhere. In the same way $b_0\le\bar h_B$.

The first hypothesis says that $\E[a_i(z)\,b_0(y)]=0$ for a uniformly random pair of orthogonal rays $(z,y)$. So $h_A(z)\,b_0(y)=0$ for almost every such pair, and averaging over $z\perp y$ gives $\bar h_A\,b_0=0$ almost everywhere. The second hypothesis gives $a_0\,\bar h_B=0$ in the same way. Together, for almost every ray,
\begin{equation}
 a_0\le\bar h_A\,[\bar h_B=0]\qquad\text{and}\qquad b_0\le\bar h_B\,[\bar h_A=0] .
\end{equation}
Let $(x,y)=(x,x_\delta)$ be a uniformly random pair at the angle $\delta$. Each of its rays is uniformly distributed, so both inequalities hold with probability one, the first at $x$ and the second at $y$. By the Cauchy-Schwarz inequality and the symmetry of the pair,
\begin{equation}
 \E[A(E)B(F)]=\E[a_0(x)\,b_0(y)]\le\Bigl(\E\bigl[\,[\bar h_A(x)=0]\,\bar h_A(x_\delta)^2\bigr]\Bigr)^{1/2}\Bigl(\E\bigl[\,[\bar h_B(x)=0]\,\bar h_B(x_\delta)^2\bigr]\Bigr)^{1/2} .
\end{equation}
By Lemma~\ref{lem:smooth}, each factor is at most $2|\delta|$ and is $o(\delta)$.
\end{proof}

\section{Qutrits: dense sets of bases and the end of the proof}\label{sec:dense}

The proof in the Letter assumes that the strategies are jointly measurable in the bases and $\lambda$. We now remove this assumption, and we show that the measurements in a dense set suffice.

\begin{theorem}\label{thm:dense}
Let $\cD_A$ and $\cD_B$ be dense sets of orthonormal bases of $\mathbb C^3$, and let $n\ge0$ and $K\ge1$ be integers. There is no protocol with shared randomness $\lambda$ and $n$ nonsignaling boxes, whose alphabets have at most $K$ elements and which may depend on $\lambda$, that satisfies Eq.~(7) for all $E\in\cD_A$ and $F\in\cD_B$.
\end{theorem}

Theorem~2 is the case in which $\cD_A$ and $\cD_B$ contain all bases and the boxes are fixed.

\begin{proof}
Suppose that such a protocol exists. By Sec.~\ref{sec:perm}, Eq.~\eqref{eq:permS} holds for all $E\in\cD_A$ and $F\in\cD_B$.

\emph{Regularization.} For each $m$, choose a Borel map $\rho_m$ from the set of all bases to a finite subset of $\cD_A$ that moves every basis by at most $1/m$, and a map $\rho'_m$ to a finite subset of $\cD_B$ with the same property. For a strategy $\sigma$ of Alice and a strategy $\omega$ of Bob let
\begin{equation}
 A_{m,\sigma}(E,\lambda)=[\sigma(\rho_m(E),\lambda)=\sigma],\qquad B_{m,\omega}(F,\lambda)=[\omega(\rho'_m(F),\lambda)=\omega] .
\end{equation}
These functions are jointly measurable, because $\rho_m$ and $\rho'_m$ take finitely many values. They are bounded in $L^2$ of the product of the uniform measure on bases and the distribution of $\lambda$. So along a subsequence they converge weakly in $L^2$ to functions $A_\sigma$ and $B_\omega$, for all of the finitely many $\sigma$ and $\omega$. The limits have values in $[0,1]$, and $\sum_\sigma A_\sigma=\sum_\omega B_\omega=1$ almost everywhere.

Let $\nu$ be a distribution of pairs of bases $(E,F)$ in which $E$ and $F$ are each uniformly distributed. The pairs in Lemma~\ref{lem:rareS} have such distributions. By Eq.~\eqref{eq:permS} at the bases $\rho_m(E)$ and $\rho'_{m'}(F)$,
\begin{equation}
 \sum_{\sigma,\omega}\E_{\nu}\E_\lambda\Bigl[A_{m,\sigma}(E,\lambda)\,B_{m',\omega}(F,\lambda)\,[\pi_{\sigma\omega}(i)=j]\Bigr]=\E_\nu\,\bigl|\braket{\rho_m(E)_i}{\rho'_{m'}(F)_j}\bigr|^2 .
\end{equation}
Both marginals of $\nu$ are uniform. Thus viewing a function of $(E,\lambda)$ or $(F,\lambda)$ as a function of $(E,F,\lambda)$ is a linear isometry of the corresponding $L^2$ spaces and preserves weak convergence. First let $m\to\infty$ along the subsequence, keeping $B_{m',\omega}$ fixed. Then let $m'\to\infty$ with $A_\sigma$ fixed. Each limit tests weak convergence against a fixed function. The right-hand side converges by continuity. So for every such $\nu$,
\begin{equation}
 \sum_{\sigma,\omega}\E_{\nu}\E_\lambda\Bigl[A_{\sigma}(E,\lambda)\,B_{\omega}(F,\lambda)\,[\pi_{\sigma\omega}(i)=j]\Bigr]=\E_\nu\,|\braket{e_i}{f_j}|^2 . \label{eq:averaged}
\end{equation}
If the strategies are jointly measurable in the basis and $\lambda$, and all bases are allowed, then Eq.~\eqref{eq:averaged} holds directly with $A_\sigma=[\sigma(E,\lambda)=\sigma]$ and $B_\omega=[\omega(F,\lambda)=\omega]$, and no limit is needed.

\emph{The contradiction.} Let $i\in\{1,2\}$ and let $\nu$ be the distribution of a random completion of a uniformly random pair of orthogonal rays $e_i\perp f_0$. The right-hand side of Eq.~\eqref{eq:averaged} with $j=0$ is zero, and all terms on the left are nonnegative. So for almost every $\lambda$ and every pair $(\sigma,\omega)$ with $\pi_{\sigma\omega}(i)=0$, we have $\E_\nu[A_\sigma(E,\lambda)B_\omega(F,\lambda)]=0$. For $j\in\{1,2\}$, repeat the argument with $e_0\perp f_j$. The expectation under this distribution vanishes for almost every $\lambda$ and every pair $(\sigma,\omega)$ with $\pi_{\sigma\omega}(0)=j$. A permutation with $\pi(0)\ne0$ has $\pi(i)=0$ and $\pi(0)=j$ for some $i,j\in\{1,2\}$. So for almost every $\lambda$, every pair $(\sigma,\omega)$ with $\pi_{\sigma\omega}(0)\ne0$ satisfies both hypotheses of Lemma~\ref{lem:rareS}.

Now let $\nu_\delta$ be the distribution of a random completion of a uniformly random pair $e_0,f_0$ at the angle $\delta$. Equation~\eqref{eq:averaged} for $i=0$, summed over $j\in\{1,2\}$, reads
\begin{equation}
 \E_\lambda\sum_{\sigma,\omega}[\pi_{\sigma\omega}(0)\ne0]\;\E_{\nu_\delta}\bigl[A_\sigma(E,\lambda)\,B_\omega(F,\lambda)\bigr]=\sin^2\delta .
\end{equation}
By Lemma~\ref{lem:rareS}, for almost every $\lambda$ each term of the sum is at most $4\delta^2$ and is $o(\delta^2)$. The number of terms is bounded. By dominated convergence, the left-hand side is $o(\delta^2)$ as $\delta\to0$. This contradicts the right-hand side.
\end{proof}

\emph{Gates.} Suppose that each party applies a finite sequence of gates from a fixed set and then measures in the computational basis. If the gates generate a dense subgroup of $SU(3)$, the bases that arise form a dense set. By Theorem~\ref{thm:dense}, no finite number of finite boxes simulates these measurements on $\ket{\Phi_3}$.

\begin{corollary}\label{cor:finite}
For any integers $n\ge 0$ and $K\ge 1$, there exist a finite set $\mathcal S$ of orthonormal bases of $\mathbb C^3$ and a number $\epsilon>0$ with the following property. For every protocol with shared randomness and $n$ nonsignaling boxes whose alphabets have at most $K$ elements, there are $E,F\in\mathcal S$ for which the distribution of the outcomes differs from Eq.~(7) by at least $\epsilon$ in total variation distance.
\end{corollary}

\begin{proof}
Let $E_1,E_2,\dots$ be a dense sequence of bases. Suppose that the claim fails. Then for every $m$ there is a protocol whose error is at most $1/m$ for all pairs among $E_1,\dots,E_m$. Pad all alphabets to size $K$ and extend the strategies arbitrarily to the rest of the sequence. For fixed $\lambda$, such a protocol determines a point $\zeta$ of a compact metrizable space: the $n$ boxes, which are points of a product of polytopes, and the two sequences of strategies $(\sigma(E_k,\lambda))_k$ and $(\omega(E_k,\lambda))_k$, which are points of a countable product of finite sets. So the $m$th protocol defines a probability distribution of $\zeta$. A subsequence of these distributions converges weakly. For all $k,l,i,j$, the probability of the outcomes $(i,j)$ for the pair $(E_k,E_l)$ is the mean of a continuous function of $\zeta$. So the limit distribution defines a protocol, with boxes that depend on the shared randomness $\zeta$, which satisfies Eq.~(7) for all pairs in the dense sequence. This contradicts Theorem~\ref{thm:dense}.
\end{proof}

The proof gives no bound on $\epsilon$ or on the size of $\mathcal S$.

\section{Qutrits: restricted sets of measurements}\label{sec:restricted}

\emph{Finitely many measurements.} If Alice and Bob each choose from a finite set of measurements, then the quantum distribution $P(i,j|E,F)$ itself is a nonsignaling box with finite alphabets. One copy of this box simulates the state for these measurements. So an impossibility result for a fixed state and arbitrary finite boxes needs infinitely many measurements, and in Corollary~\ref{cor:finite} the set $\mathcal S$ must depend on $n$ and $K$.

For $\ket{\Phi_3}$ and basis measurements, a finite list on just one side already suffices for a simulation. Suppose Alice has $m$ possible bases. Given his basis, Bob samples a permutation $\pi_r$ for each of Alice's bases $r$, using the decomposition of $3P$ in Sec.~\ref{sec:perm}. Alice inputs $r$ to a box and Bob inputs his list of $m$ permutations. The box returns a uniform $I$ to Alice and $\pi_r(I)$ to Bob. Both marginals are uniform, so the box is nonsignaling, and Bob has at most $6^m$ possible inputs.

\begin{proposition}\label{prop:binary}
There is a nonsignaling box with finite alphabets such that one copy of it and shared randomness simulate $\ket{\Phi_3}$ for all measurements with two outcomes on Alice's side and all orthonormal bases on Bob's side.
\end{proposition}

\begin{proof}
A measurement $\{M,I-M\}$ is a mixture of projective measurements, because the extreme points of the set $\{0\le M\le I\}$ are the projectors. Alice selects one of them with private randomness. Exchanging the labels if necessary, her measurement is $\{\Pi,I-\Pi\}$, where $\Pi$ is zero or the projector onto the complex conjugate of a ray $x$. For a rank-one $\Pi$, Bob's outcome $J$ is uniform, and given $J=j$, Alice obtains the outcome $\Pi$ with probability $|\braket{x}{f_j}|^2$.

By Theorem~D.1 of Ref.~\cite{s-dsv}, there is a protocol with shared randomness and a message $c$ from a finite set $\mathcal C$ with the following property. A sender who knows the ray $x$ chooses $c$, and a receiver who knows the basis $F$ and $c$ announces an outcome $j$ with probability $|\braket{x}{f_j}|^2$. We include the private randomness of both parties in the shared randomness. Then the message is a function of $x$ and the shared randomness, and the receiver's outcome is $t(c)$ for a table $t\colon\mathcal C\to\{0,1,2\}$ that is a function of $F$ and the shared randomness. Consider the box that takes $c\in\mathcal C$ from Alice and a table $t$ from Bob, returns a uniform $J\in\{0,1,2\}$ to Bob, and returns the bit $[J=t(c)]$ to Alice. Alice's bit is $1$ with probability $1/3$ for all inputs, and Bob's output is uniform for all inputs. So the box is nonsignaling. Alice announces the outcome $\Pi$ when her bit is $1$. Then
\begin{equation}
 \Pr[\text{Alice announces }\Pi,\ J=j]=\tfrac13\Pr[t(c)=j]=\tfrac13|\braket{x}{f_j}|^2 ,
\end{equation}
as required. For $\Pi=0$, Alice enters any fixed message and always announces the complementary outcome. Bob follows the same protocol and still obtains a uniform $J$.
\end{proof}

By Ref.~\cite{s-dsv}, $|\mathcal C|<2^{357}$. The box of Proposition~\ref{prop:binary} samples one row of the matrix $|\braket{e_i}{f_j}|^2$. Theorem~2 shows that all three rows cannot be sampled together.

\section{Local dimension four and above}\label{sec:higher}

\emph{Boxes are simulated by communication.} Consider a protocol with $n$ nonsignaling boxes with finite alphabets. Alice runs her strategy alone: for each box she samples her output from the marginal $P_k(a_k|x_k)$. She sends all her inputs and outputs to Bob. Bob runs his strategy, and for each box he samples his output from the conditional distribution $P_k(a_k,b_k|x_k,y_k)/P_k(a_k|x_k)$. The transcripts then have the probability $\prod_kP_k(a_k,b_k|x_k,y_k)$, as in the protocol with boxes. The message has finitely many values.

\emph{Maximally entangled states.} By Theorem~C.5 and Corollary~C.6 of Ref.~\cite{s-dsv}, for every $d\ge4$ there is a family of local projective measurements with two outcomes on $\ket{\Phi_d}$ that no finite amount of one-way communication simulates. Hence no finite number of finite boxes simulates it. We give the extension to unequal Schmidt coefficients below, including the argument for strategies without a measurability assumption on the settings.

\begin{proposition}\label{prop:rank4}
Let $\ket\psi=\sum_ks_k\ket{kk}$ be a state with at least four positive Schmidt coefficients. No finite amount of one-way communication and no finite number of finite nonsignaling boxes simulates all local projective measurements with two outcomes on $\ket\psi$.
\end{proposition}

\begin{proof}
Let $s_0,\dots,s_3>0$, let $s_*$ be the smallest of them, and let $S=\operatorname{diag}(s_0,\dots,s_3)$. For rays $x,y$ in the span $\mathbb C^4$ of the first four basis vectors, let Alice test the unit vector proportional to $S^{-1}\bar x$ and let Bob test $y$. Both tests succeed with the probability $|\braket xy|^2/\|S^{-1}\bar x\|^2$. When her test succeeds, Alice reports success with probability $s_*^2\|S^{-1}\bar x\|^2\le1$ and otherwise reports failure. Thus the probability that both report success is $s_*^2|\braket xy|^2$.

We follow de Gois, Santos, and Vieira~\cite{s-dsv}. In a one-way simulation, let $A_c(x,\lambda)$ be the probability that Alice sends $c$ and reports success. Let $B_c(y,\lambda)$ be Bob's probability of success on receiving $c$. The joint probability is $\sum_c\E_\lambda[A_c(x,\lambda)B_c(y,\lambda)]$. Write $\nu_t$ for the uniform distribution on pairs of rays in $\mathbb C^4$ with $|\braket xy|^2=t$. Averaging gives
\[
 s_*^2t=\sum_c\E_\lambda a_c(t,\lambda),\qquad
 a_c(t,\lambda)=\E_{\nu_t}[A_c(x,\lambda)B_c(y,\lambda)] .
\]
If the responses are measurable only in $\lambda$ for fixed settings, first round $x,y$ to finite nets and take the two successive weak limits of Sec.~\ref{sec:dense}. Both marginals of every $\nu_t$ are uniform, and the joint success probability is continuous in $x,y$. Thus the same identity holds for the resulting jointly measurable functions with values in $[0,1]$.

At $t=0$, nonnegativity gives $a_c(0,\lambda)=0$ for every message and almost every $\lambda$. By Lemma~B.2 of Ref.~\cite{s-dsv}, $a_c(t,\lambda)/t$ tends to zero and is at most $8$ for $0<t\le1/2$. Divide the identity by $t$ and apply dominated convergence. With finitely many messages this gives $s_*^2=0$, a contradiction.
\end{proof}

\section{Qutrits: a finite expected number of boxes}\label{sec:expected}

Theorem~2 concerns protocols with a fixed number of boxes. We now describe a protocol that simulates all measurements in orthonormal bases on $\ket{\Phi_3}$ exactly, in which the number of boxes depends on the shared randomness and has a finite mean. It uses PR boxes and their analog modulo 3~\cite{s-blmppr}, which takes $x,y\in\mathbb Z_3$ and returns uniform $a,b\in\mathbb Z_3$ with $b-a=xy$.

\emph{Weights of the six permutations.} Let $M_{ij}=|\braket{e_i}{f_j}|^2$. The permutations of $\mathbb Z_3$ are $\pi^+_k(i)=i+k$ and $\pi^-_l(i)=l-i$ for $k,l\in\mathbb Z_3$. The entry $(i,j)$ is used by exactly two of them, $\pi^+_{j-i}$ and $\pi^-_{i+j}$. So in every decomposition of the doubly stochastic matrix $M$ into permutations with weights $p(\pi)$, the number $m_{kl}=M_{i,i+k}$ with $2i=l-k$ equals $p(\pi^+_k)+p(\pi^-_l)$. Such a decomposition exists by the Birkhoff-von Neumann theorem. Subtracting the smallest weight of the $\pi^-_l$ from each of them and adding it to each $p(\pi^+_k)$ gives the decomposition
\begin{equation}
 p(\pi^+_k)=\min_l m_{kl},\qquad p(\pi^-_l)=m_{0l}-\min_{l'}m_{0l'} . \label{eq:weights}
\end{equation}
These six weights are nonnegative, they add up to one, and $\sum_\pi p(\pi)\,[\pi(i)=j]=M_{ij}$.

\emph{Approximations.} Let $\epsilon_n=2^{-n}/512$. Each party describes each of its three projectors by nine real coordinates in $[-1,1]$ (the diagonal entries and the real and imaginary parts of the entries above the diagonal) and rounds them to $n+16$ binary digits. From the rounded coordinates, $M_{ij}=\tr(\ket{e_i}\bra{e_i}\,\ket{f_j}\bra{f_j})$ is obtained with an error of at most $45\cdot2^{-n-16}$, and Eq.~\eqref{eq:weights} gives approximations $\hat p^{\,n}(\pi)$ with $|\hat p^{\,n}(\pi)-p(\pi)|\le\epsilon_n$. Let $\pi_*$ be the first permutation, in a fixed order, that maximizes $\hat p^{\,0}$. Then $p(\pi_*)\ge1/6-2\epsilon_0>1/8$. For $n\ge0$ define
\begin{equation}
 W^n(\pi)=(1-2^{-n})\,\max\bigl(\hat p^{\,n}(\pi)-3\epsilon_n,0\bigr)\ \ (\pi\ne\pi_*),\qquad W^n(\pi_*)=1-2^{-n}-\sum_{\pi\ne\pi_*}W^n(\pi) .
\end{equation}
Then $W^0=0$ and $W^n\to p$. For $\pi\ne\pi_*$, the maximum lies between $\max(p(\pi)-4\epsilon_n,0)$ and $\max(p(\pi)-2\epsilon_n,0)$. Since $4\epsilon_n=2\epsilon_{n-1}$, $W^n(\pi)\ge W^{n-1}(\pi)$, and a short computation gives $W^n(\pi)-W^{n-1}(\pi)\le2^{-n}p(\pi)+6\epsilon_n$. The sum of the five increases is therefore at most $2^{-n}(1-p(\pi_*))+30\epsilon_n<2^{-n}$, so $W^n(\pi_*)$ increases too. Hence $2^n(W^n-W^{n-1})$ is a probability distribution on the six permutations for every $n\ge1$, and
\begin{equation}
 \sum_{n\ge1}2^{-n}\cdot2^n\,(W^n-W^{n-1})=p .
\end{equation}

\emph{The protocol.} The shared randomness selects $n\ge1$ with probability $2^{-n}$. The distribution $2^n(W^n-W^{n-1})$ has dyadic entries with $O(n)$ digits. A Boolean circuit of size $O(n^2)$ computes these entries by ordinary binary arithmetic from the coordinates that each party rounds separately at levels $0,n-1,n$ and uses $O(n)$ shared random bits to sample a permutation $\pi(i)=(-1)^{\gamma}i+k$ from this distribution. The parties evaluate the circuit on distributed bits: every wire carries a bit that is the sum of a bit of Alice and a bit of Bob. Sums are computed locally, and each product costs two PR boxes, by Lemma~\ref{lem:products}. At the end, Alice holds $\gamma_A$ and Bob holds $\gamma_B$ with $\gamma_A\oplus\gamma_B=\gamma$, and they hold strings $\kappa_A,\kappa_B\in\{0,1\}^2$ whose bitwise sum encodes $k\in\mathbb Z_3$. Neither party needs to reconstruct $\pi$.

Use $00,01,10$ for $0,1,2$, respectively, and decode $11$ as $0$. The unused string can occur in a box input, but only when Alice's input to that box is zero. For each of the four strings $l\in\{0,1\}^2$, the parties use one box modulo 3. Alice enters $[\kappa_A=l]$, and Bob enters $(-1)^{\gamma_B}$ times the element of $\mathbb Z_3$ that $l\oplus\kappa_B$ encodes. Let $a$ and $b$ be the sums of their four outputs. Then $a$ is uniform and $b-a=(-1)^{\gamma_B}k$. Alice announces $I=(-1)^{\gamma_A}a$ and Bob announces $J=(-1)^{\gamma_B}b$. Then $J=(-1)^{\gamma}I+k=\pi(I)$, and $I$ is uniform and independent of $\pi$. So
\begin{equation}
 \Pr[I=i,\,J=j]=\tfrac13\Pr[\pi(i)=j]=\tfrac13M_{ij} ,
\end{equation}
which is Eq.~(7). The number of boxes is $O(n^2)$ with probability $2^{-n}$, so its mean is finite.

\section{Qubits: restricted sets of measurements}\label{sec:finite}

Theorem~1 concerns all projective measurements. Fewer PR boxes suffice when a party chooses among few measurements. For finitely many measurements with two outcomes on both sides, Barrett and Pironio (Ref.~\cite{s-bp}, Corollary~2) and Jones and Masanes (Ref.~\cite{s-jm}, Result~3) proved that PR boxes simulate all nonsignaling correlations. This section gives the number of boxes in two cases.

\subsection{Finitely many measurements for one party}

Suppose that Bob's measurement is one of $m$ measurements with two outcomes, and that both parties know these $m$ measurements. Alice's measurement is an arbitrary measurement with two outcomes. Then shared randomness and $m-1$ PR boxes, used in parallel, simulate every state of every dimension. In particular, two PR boxes suffice for two qubits when Bob measures one of the three Pauli observables, and one PR box suffices when he has two measurements.

To prove this, each party first exchanges the labels $\pm1$ of its measurement if the outcome $-1$ has a probability above $1/2$. For Bob's $k$th measurement, let $w_k\le1/2$ be the probability that he obtains $-1$. Let $w_A\le1/2$ be the probability that Alice obtains $-1$, and let $t_k\le\min(w_A,w_k)$ be the probability that both parties obtain $-1$ when Bob uses his $k$th measurement. Alice knows the state, her measurement and Bob's $m$ measurements, so she can compute all these numbers. Bob uses his $j$th measurement, and he can compute $w_j$.

The parties share $U$ and $\kappa$ as in Steps~1 and~2 of the Letter. Alice announces $+1$ if $U>w_A$, and Bob announces $+1$ if $U>w_j$. Otherwise Alice announces $(-1)^{g_A\oplus\kappa}$ and Bob announces $(-1)^{g_B\oplus\kappa}$, with the following bits $g_A$ and $g_B$. Alice draws independent bits $z_1,\dots,z_m$ with
\[
 \Pr[z_k=0]=\frac{t_k}{\min(w_A,w_k)} ,
\]
and she sets $z_k=0$ if the denominator vanishes. The bit that the protocol needs is $z_j$, and Alice does not know $j$. But
\[
 z_j=z_1\oplus\bigoplus_{k=2}^{m}(z_1\oplus z_k)\,[\,j=k\,] .
\]
Alice can compute $z_1\oplus z_k$, and Bob can compute $[\,j=k\,]$. By Lemma~\ref{lem:products}, $m-1$ PR boxes in parallel give the parties bits $g_A$ and $g_B$ with $g_A\oplus g_B=z_j$. Now Alice announces $-1$ with probability $2w_A\cdot\tfrac12=w_A$, and Bob with probability $w_j$. If $\min(w_A,w_j)=0$, the joint probability of $-1,-1$ is zero, as required. Otherwise both announce $-1$ when $U\le\min(w_A,w_j)$, $z_j=0$ and $\kappa=g_A\oplus1$. These three events are independent, so the probability is
\[
 2\min(w_A,w_j)\cdot\frac{t_j}{\min(w_A,w_j)}\cdot\frac12=t_j .
\]
The two marginals and $t_j$ determine the distribution of the two outcomes. Finally each party exchanges its labels back. The proof uses only the three numbers $w_A$, $w_j$ and $t_j$. So it applies to all nonsignaling correlations with two outcomes for each party and $m$ inputs for one party. The protocol of Ref.~\cite{s-jm} also writes the required bit as a sum of products.

\emph{Two boxes are necessary for some three measurements.} Brunner, Gisin, and Scarani~\cite{s-bgs} consider three measurements for each party. Let $P_{ij}$ be the probability that both parties obtain $+1$ when Alice uses her $i$th measurement and Bob his $j$th, and let $P^A_i$ and $P^B_j$ be the probabilities that Alice and Bob obtain $+1$, for $i,j\in\{0,1,2\}$. Every protocol with shared randomness and one PR box satisfies (Ref.~\cite{s-bgs}, Eq.~(7))
\begin{equation}
 P_{00}+P_{01}+P_{02}+P_{10}+P_{11}-P_{12}+P_{20}-P_{21}-2P^A_0-2P^B_0-P^B_1\le0 , \label{eq:bgs}
\end{equation}
and Ref.~\cite{s-bgs} finds numerically that $\ket{\psi_\theta}$ violates this inequality for $0<\theta\lesssim2\pi/19$. Here is an example with rational numbers. Let $\tan\theta=1/4$, and let the directions be
\begin{equation}
 \vec a_0=\vec b_0=-\hat z,\qquad \vec a_{1,2}=\frac{\mp24\,\hat x-7\,\hat z}{25},\qquad \vec b_{1,2}=\frac{\mp8\,\hat x-15\,\hat z}{17} .
\end{equation}
For directions in the $x$-$z$ plane, $P_{ij}=\tfrac14[1+\cos2\theta\,(a_z+b_z)+a_zb_z+\sin2\theta\,a_xb_x]$ and $P^A_i=\tfrac12(1+\cos2\theta\,a_z)$, with $\cos2\theta=15/17$ and $\sin2\theta=8/17$. The left-hand side of Eq.~\eqref{eq:bgs} is then $21/7225>0$. So one PR box does not suffice for these measurements, and the two boxes of the protocol above are necessary. We do not know whether two boxes are necessary when Bob measures a Pauli observable and Alice's direction is arbitrary. One box suffices when Alice also measures a Pauli observable, as we show next.

\subsection{Three orthogonal directions for each party}

\begin{proposition}\label{prop:orthogonal}
Let $\rho$ be a state of two qubits. Suppose that Alice measures the spin along one of three mutually orthogonal directions, and that Bob measures the spin along one of three mutually orthogonal directions of his own. Then shared randomness and one PR box simulate $\rho$ for these nine pairs of measurements.
\end{proposition}

The Pauli observables $X,Y,Z$ of each qubit are an example. One box is necessary in some cases. For the maximally entangled state, the observables $Z,X$ of Alice and $(Z\pm X)/\sqrt2$ of Bob violate the Clauser-Horne-Shimony-Holt inequality, and each pair extends to three orthogonal directions. The directions of Eq.~\eqref{eq:bgs} lie in one plane, so the condition of orthogonality cannot be dropped. The last step of the proof is a computation with integers, which a script verifies.

\begin{proof}
Let $A_1,A_2,A_3$ be Alice's three observables and $B_1,B_2,B_3$ be Bob's. They have the eigenvalues $\pm1$. We write $\langle\,\cdot\,\rangle=\tr(\rho\;\cdot\,)$ and $A_iB_j$ for $A_i\otimes B_j$.

\emph{Sign matrices from one box.} Suppose that Alice enters a bit $x_i$ that depends on her measurement, and that Bob enters a bit $y_j$. Let $a$ and $b$ be the outputs of the box. With bits $f_i$ and $g_j$ and the shared uniform bit $\kappa$, Alice announces $(-1)^{f_i\oplus a\oplus\kappa}$ and Bob announces $(-1)^{g_j\oplus b\oplus\kappa}$. Each sign is uniform, and the product of the two signs is
\begin{equation}
 S_{ij}=(-1)^{f_i\oplus g_j\oplus x_iy_j} . \label{eq:signs}
\end{equation}
Let $\mathcal S$ be the set of the $3\times3$ matrices with entries $\pm1$ in which two rows are equal up to a sign. Every matrix of the form~\eqref{eq:signs} is in $\mathcal S$, because two of the bits $x_1,x_2,x_3$ are equal. Conversely, every matrix in $\mathcal S$ has this form: if rows $1$ and $2$ are equal up to a sign, take $x_1=x_2=0$ and $x_3=1$, let $g_j$ encode row~1, let $y_j$ say whether row~3 differs from row~1 in column $j$, and let $f_i$ encode the signs of the rows. In the same way, every matrix of signs with at most two rows has the form~\eqref{eq:signs}, and so has every matrix of signs with at most two columns, with the parties exchanged.

Up to a sign there are four rows of three signs, and a matrix of signs outside $\mathcal S$ contains three of them. Change the signs of columns so that the missing row is $(1,1,1)$. Then change the signs of rows and permute the rows. This gives
\begin{equation}
 H_0=\begin{pmatrix}1&-1&-1\\-1&1&-1\\-1&-1&1\end{pmatrix} . \label{eq:h0}
\end{equation}
If one changes the sign of one off-diagonal entry of $H_0$, or of two diagonal entries, then two rows become equal up to a sign.

\emph{The protocol.} Let $U$ be the shared number of Step~1 of the Letter, so that $U'=1-2U$ is uniform in $[0,1]$. If $U'<|\langle A_i\rangle|$, Alice announces the sign of $\langle A_i\rangle$. Otherwise she announces a uniform sign, which we specify below. Bob does the same with $\langle B_j\rangle$. The means of the two outcomes are then $\langle A_i\rangle$ and $\langle B_j\rangle$. Consider the mean of the product of the two outcomes. The runs in which both signs are fixed contribute $\operatorname{sgn}(\langle A_i\rangle\langle B_j\rangle)\min(|\langle A_i\rangle|,|\langle B_j\rangle|)$. The runs in which one sign is fixed and the other is uniform contribute zero. Both signs are uniform with probability
\begin{equation}
 q_{ij}=1-\max(|\langle A_i\rangle|,|\langle B_j\rangle|) ,
\end{equation}
and these runs must contribute
\begin{equation}
 \Delta_{ij}=\langle A_iB_j\rangle-\operatorname{sgn}(\langle A_i\rangle\langle B_j\rangle)\min(|\langle A_i\rangle|,|\langle B_j\rangle|) . \label{eq:residual}
\end{equation}
Let $q_{\min}=\min_{ij}q_{ij}$. If $U'\ge1-q_{\min}$, all six measurements have uniform signs. In these runs the parties select a matrix $S\in\mathcal S$ with the shared randomness and use the box as in Eq.~\eqref{eq:signs}. The mean of $S$ can be any matrix $C$ in the convex hull $\operatorname{conv}\mathcal S$. If $U'<1-q_{\min}$, at least one measurement has a fixed sign. The measurements with uniform signs then form at most two rows or at most two columns, and both parties know which, because they know $U'$. So one box gives every matrix of signs for these measurements, and with shared randomness every matrix of means with entries in $[-1,1]$. The pair $(i,j)$ has two uniform signs and $U'<1-q_{\min}$ with probability $q_{ij}-q_{\min}$. The parties use the same mean $c_{ij}$ in all these runs. The protocol is correct if $\Delta_{ij}=q_{\min}C_{ij}+(q_{ij}-q_{\min})c_{ij}$ for all $i,j$. So the proposition follows from the claim
\begin{equation}
 \text{there is a } C\in\operatorname{conv}\mathcal S \text{ with } |\Delta_{ij}-q_{\min}C_{ij}|\le q_{ij}-q_{\min} \text{ for all } i,j . \label{eq:claim}
\end{equation}

\emph{Reduction to two inequalities.} The matrices that satisfy the condition of Eq.~\eqref{eq:claim} in place of $\Delta$ form a compact convex set. By the separation theorem, $\Delta$ belongs to this set if the value of every linear functional at $\Delta$ is at most its maximum on the set. Write the coefficients of a functional as $\gamma_{ij}H_{ij}$ with $\gamma_{ij}\ge0$ and $H_{ij}=\pm1$. Because $\sum_{ij}\gamma_{ij}H_{ij}S_{ij}=\sum_{ij}\gamma_{ij}-2\sum_{S_{ij}\ne H_{ij}}\gamma_{ij}$, the claim~\eqref{eq:claim} holds if, for all $\gamma$ and $H$,
\begin{equation}
 \sum_{ij}\gamma_{ij}\,(q_{ij}-H_{ij}\Delta_{ij})\ \ge\ 2q_{\min}\min_{S\in\mathcal S}\sum_{S_{ij}\ne H_{ij}}\gamma_{ij} . \label{eq:dual}
\end{equation}
Every term on the left is nonnegative:
\begin{equation}
 q_{ij}-H_{ij}\Delta_{ij}=1-H_{ij}\langle A_iB_j\rangle-|\langle A_i\rangle-H_{ij}\langle B_j\rangle|\ \ge0 . \label{eq:term}
\end{equation}
For the equality, put $s=\langle A_i\rangle$ and $t=H_{ij}\langle B_j\rangle$. The number $|s-t|$ is $\max(|s|,|t|)-\min(|s|,|t|)$ if $st\ge0$, and it is $\max(|s|,|t|)+\min(|s|,|t|)$ if $st\le0$. For the inequality, two outcomes $\alpha,\beta=\pm1$ satisfy $|\alpha-H_{ij}\beta|=1-H_{ij}\alpha\beta$, and the mean of an absolute value is at least the absolute value of the mean.

If $H\in\mathcal S$, the right-hand side of Eq.~\eqref{eq:dual} vanishes. Let $H\notin\mathcal S$. Replacing $A_i$ by $-A_i$ changes the sign of row $i$ of $\Delta$. If row $i$ of $H$ changes its sign as well, both sides of Eq.~\eqref{eq:dual} are unchanged. The same holds for the columns and for permutations of the observables. So we can assume that $H=H_0$, and the observables are still spins along three orthogonal directions on each side. By the property of $H_0$ stated after Eq.~\eqref{eq:h0}, the minimum in Eq.~\eqref{eq:dual} is at most
\begin{equation}
 \min\Bigl(\min_{i\ne j}\gamma_{ij},\ \min_{i<j}(\gamma_{ii}+\gamma_{jj})\Bigr) .
\end{equation}
If this number is zero, Eq.~\eqref{eq:dual} holds. Otherwise we scale $\gamma$ so that this number is $2$. Then $\gamma_{ij}\ge2$ for $i\ne j$, and $\gamma_{ii}+\gamma_{jj}\ge2$ for $i<j$. By Eq.~\eqref{eq:term}, the left-hand side of Eq.~\eqref{eq:dual} does not increase when a weight decreases, and it is linear in the weights. So it suffices to take $\gamma_{ij}=2$ for $i\ne j$ and to take for $(\gamma_{11},\gamma_{22},\gamma_{33})$ a vertex of the set of nonnegative triples whose pairwise sums are at least $2$. The vertices are $(1,1,1)$ and the permutations of $(2,2,0)$. A simultaneous permutation of Alice's and of Bob's observables leaves $H_0$ unchanged. So it remains to prove
\begin{equation}
 \sum_{ij}\gamma_{ij}\bigl(1-H_{ij}\langle A_iB_j\rangle-|\langle A_i\rangle-H_{ij}\langle B_j\rangle|\bigr)\ \ge\ 4q_{\min} \label{eq:two}
\end{equation}
for $H=H_0$ and for the two sets of weights with $\gamma_{ij}=2$ for $i\ne j$ and $(\gamma_{11},\gamma_{22},\gamma_{33})=(1,1,1)$ or $(2,2,0)$.

\emph{The matrix inequality.} A rotation of Alice's qubit takes her observables to $(X,Y,Z)$ or to $(-X,-Y,-Z)$, and the same holds for Bob. We apply the rotations to $\rho$ instead. Replacing all three $A_i$ by $-A_i$ in Eq.~\eqref{eq:two} has the same effect as replacing $H$ by $-H$. So it suffices to prove Eq.~\eqref{eq:two} for every state $\rho$ with the Pauli observables on both sides and $H=\pm H_0$. Let $(L_1,\dots,L_6)=(A_1,A_2,A_3,B_1,B_2,B_3)$, so that $1-q_{\min}=\max_l|\langle L_l\rangle|$. Let $\epsilon_{ij}=\pm1$ be the sign of $\langle A_i\rangle-H_{ij}\langle B_j\rangle$, and either sign if this number vanishes. Then
\begin{equation}
 \sum_{ij}\gamma_{ij}\,|\langle A_i\rangle-H_{ij}\langle B_j\rangle|=\sum_{l=1}^6\zeta_l\langle L_l\rangle ,\qquad
 \zeta_i=\sum_j\gamma_{ij}\epsilon_{ij},\quad \zeta_{3+j}=-\sum_i\gamma_{ij}H_{ij}\epsilon_{ij} .
\end{equation}
Let $\nu=(\nu_1,\dots,\nu_6)$ be the vector with $\sum_l|\nu_l|=1$ that is proportional to
\begin{equation}
 \operatorname{sgn}(\zeta_l)\,\max\bigl(0,\ |\zeta_l|-\max_k|\zeta_k|+4\bigr) . \label{eq:nu}
\end{equation}
The first row of $\gamma$ has entries $(1,2,2)$ or $(2,2,2)$, so its signed sum $\zeta_1$ cannot vanish. Thus a largest $|\zeta_l|$ is positive, and the corresponding entry of Eq.~\eqref{eq:nu} has absolute value $4$. We take $\operatorname{sgn}(0)=0$. Now $\sum_l\nu_l\langle L_l\rangle\le1-q_{\min}$. Hence Eq.~\eqref{eq:two} follows by taking the mean in the state $\rho$ of the matrix inequality (the left-hand side is positive semidefinite)
\begin{equation}
 \Bigl(\sum_{ij}\gamma_{ij}-4\Bigr)I-\sum_{ij}\gamma_{ij}H_{ij}\,A_iB_j-\sum_{l=1}^6(\zeta_l-4\nu_l)\,L_l\ \ge\ 0 . \label{eq:matrix}
\end{equation}
There are two choices of weights, two choices of $H$ and $2^9$ choices of $\epsilon$. We check the resulting $2048$ Hermitian matrices by Sylvester's criterion. For each matrix, multiply the left-hand side of Eq.~\eqref{eq:matrix} by the sum of the absolute values of the six entries in Eq.~\eqref{eq:nu}, before normalization. The scaled matrix has Gaussian integer entries. Over all cases, the minima of its leading principal minors of orders $1,2,3,4$, respectively, are
\[
 36,\qquad 1792,\qquad 53248,\qquad 983040 .
\]
All four are positive. The supplemental script \texttt{check\_restricted\_measurements.py} uses exact fractions. It computes the minor of order $k$ by multiplying the first $k$ pivots of Gaussian elimination without row exchanges. It also checks the statements on sign matrices and the example of Eq.~\eqref{eq:bgs}.
\end{proof}


\begin{thebibliography}{99}
\bibitem{sm} See \SupplementLink{} for the proofs that are not given in the text.
\end{thebibliography}
\end{document}